%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,enumitem,needspace,tikz,xcolor}
\usetikzlibrary{arrows.meta,shapes.geometric,patterns,positioning,calc}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\makeatletter
\def\@cite#1#2{[{#1\if@tempswa ,\nobreakspace #2\fi}]}
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus.2ex}{\normalfont\Large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}}
\makeatother
\hypersetup{
  pdftitle={The Burns-Matveev (2021) Lorentzian 3-sphere problem has a negative answer},
  pdfauthor={Dave Goel},
  pdfkeywords={projectively equivalent metrics, geodesically equivalent metrics, Lorentzian 3-manifolds, 3-sphere, Burns-Matveev Question 12.0.5, Benenti tensor}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\dvol}{d\mathrm{vol}}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\Lie}{\mathcal{L}}
\newcommand{\catalogueref}{Rem.~\ref{rem:other-closed}; \cite[Sec.~8]{G}}
\newcommand{\solref}{Rem.~\ref{rem:bm11-conj}}
\newcommand{\extrafamily}{}

\title{The Burns--Matveev (2021) Lorentzian 3-sphere problem\\ has a negative answer}
\author{Dave Goel}
\date{\small First version: December 3, 2026. This version: December 4, 2026.}

\begin{document}
\maketitle

\begin{abstract}
Two pseudo-Riemannian metrics on the same smooth manifold are \emph{projectively} (or \emph{geodesically}) \emph{equivalent} if they share the same unparametrized geodesics. In Riemannian geometry, the \mbox{$3$-sphere} and all lens spaces admit abundant non-proportional projectively equivalent metrics. In \emph{Open Problems and Questions about Geodesics} (2021), Burns and Matveev posed as the simplest global test problem in indefinite signature whether the $3$-sphere admits two non-proportional projectively equivalent Lorentzian metrics (Question~12.0.5). We answer this question in the negative: any two smooth ($C^\infty$) projectively equivalent Lorentzian metrics on the $3$-sphere must be constant multiples of one another, with no analyticity, completeness, symmetry, or genericity assumptions. By passage to the universal cover, the same rigidity holds on every closed smooth $3$-manifold with finite fundamental group, including all lens spaces, prism manifolds, and the Poincar\'e homology sphere. Explicit smooth counterexamples with discrete common isometry group---on a simply connected noncompact $3$-manifold and on a closed, orientable, time-orientable, geodesically complete rational homology $3$-sphere---show that both compactness and finiteness of the fundamental group are necessary.\footnotemark[1]
\end{abstract}
\footnotetext[1]{\raggedright Expanded version, with further results~\cite{G}: \url{https://doi.org/10.5281/zenodo.24816886}}
\setcounter{footnote}{1}

\section{Introduction}\label{sec:intro}

We resolve Question~12.0.5 of Burns and Matveev~\cite{BuM21} in the negative: on the $3$-sphere $S^3$, no two non-proportional smooth Lorentzian metrics are projectively equivalent.

\begin{figure}[p]
\centering
\input{figures/fig1_focused_v104}
\caption{Visual summary of our four main results against prior literature: (a) tangent-plane unit contours on $S^3$ contrasting a Riemannian projective pullback (circle vs.\ ellipse) with Lorentzian rigidity (homothetic hyperbolas, $\bar{g}=c\,g$, Theorem~\ref{thm:main}); (b) finite-$\pi_1$ covering rigidity (Corollary~\ref{cor:finite-pi1}) versus four shared geodesics with distinct null slopes on our $b_1 = 0$ $\mathrm{Sol}$ semi-bundle (Proposition~\ref{prop:sol-sharp}); and (c) compact $S^3$ global-root rigidity versus noncompact chamber-root switching $\{3\}\to\{2,3\}\to\{2\}$ across connected components (chambers) of the simple-spectrum locus (Proposition~\ref{prop:noncompact}). Here~\cite[Cor.~1.13*]{BM15} refers to \texttt{arXiv:1301.2492v2} (Corollary~1.12 in the accepted manuscript).}
\label{fig:tldr}
\end{figure}

Recall that two pseudo-Riemannian metrics $g$ and $\bar{g}$ on a smooth manifold $M$ are \emph{projectively} (or \emph{geodesically}) \emph{equivalent} when they have the same unparametrized geodesics. Understanding the freedom in reconstructing a metric from its unparametrized geodesics is a classical theme going back to Lagrange, Beltrami, Dini, Levi-Civita~\cite{LC1896}, and Weyl; in general relativity, unparametrized geodesics describe the trajectories of freely falling test particles, so projective equivalence asks whether particle paths determine a spacetime metric up to constant rescaling. A central tool is the \emph{Benenti--Sinjukov tensor}~$L$ (defined in equation~\eqref{eq:L-def} of Section~\ref{sec:prelim}), a $g$-self-adjoint $(1,1)$-tensor measuring $\bar{g}$ against~$g$; $L$ is a constant multiple of the identity precisely when the metrics are proportional. Locally, around regular points where the Jordan type of~$L$ is locally constant, projectively equivalent metrics were classified in Riemannian signature by Levi-Civita~\cite{LC1896} and in arbitrary signature by Bolsinov and Matveev~\cite{BM11,BM15}. Globally, in Riemannian dimension~$3$, Matveev~\cite{Mat02,Mat03} classified the underlying topologies: a closed connected orientable $3$-manifold admits two non-proportional projectively equivalent Riemannian metrics if and only if it is a lens space (including $S^3$ itself, where Beltrami projective maps of the round metric and ellipsoids with distinct semi-axes give rich families) or a Seifert fibered space with zero Euler number.

In indefinite signature, however, variational methods fail, null vectors break positive-definiteness, and the Benenti--Sinjukov endomorphism can develop non-diagonalizable real Jordan blocks and flat-bump eigenvalue switching at singular points. In their survey \emph{Open Problems and Questions about Geodesics}~\cite{BuM21},\footnote{Growing out of the 2010 Chern Institute workshop on geodesics; this question first appeared in the September 2014 preprint revision \texttt{arXiv:1308.5417v2}, p.~29, as Question~12.0.6 for indefinite signature, and as Question~12.0.5 on p.~35 of \texttt{arXiv:1308.5417v3} and in the 2021 journal volume.} Burns and Matveev observed that ``if the metrics have arbitrary signature, virtually nothing is known'' globally, and posed the $3$-sphere as the simplest test case~\cite[Question~12.0.5]{BuM21}:
\begin{quote}
\emph{Can a $3$-dimensional sphere admit two non-proportional projectively equivalent metrics of Lorentzian signature?}
\end{quote}
Prior to the present paper, rigidity was known for a $C^2$-generic metric in arbitrary signature (Kruglikov and Matveev~\cite[Corollary~3]{KM16}, recalled directly before Question~12.0.5 in~\cite{BuM21}) and for pairs of metrics that are both left-invariant on $S^3 \cong \mathrm{SU}(2)$ (Bokan, \v{S}ukilovi\'c, and Vukmirovi\'c~\cite[Theorem~3.1]{BSV19}). Moreover, on $S^3$, a nonreal eigenvalue of the Benenti tensor of a hypothetical pair was already excluded by Bolsinov and Matveev~\cite[Corollary~1.13 in \texttt{arXiv:1301.2492v2}; Corollary~1.12 in the accepted manuscript]{BM15}, who showed that a nonreal eigenvalue forces a closed $3$-manifold to be finitely covered by $T^3$. The entire nongeneric smooth real-spectrum regime on $S^3$ remained open (Figure~\ref{fig:tldr}).

Our main theorem settles Burns--Matveev Question~12.0.5 unconditionally in $C^\infty$, demonstrating a complete signature reversal between Riemannian and Lorentzian geometry on $S^3$.

\begin{theorem}[Negative answer to Burns--Matveev Question~12.0.5]\label{thm:main}
Let $g$ and $\bar{g}$ be two smooth ($C^\infty$) Lorentzian metrics on the $3$-sphere $S^3$ that are projectively equivalent. Then $\bar{g} = c\,g$ for a nonzero real constant $c$.
\end{theorem}

No assumption of real-analyticity, geodesic completeness, continuous symmetry, or generic eigenvalue structure is made in Theorem~\ref{thm:main}. Pulling back a projectively equivalent pair to the compact universal cover immediately extends rigidity to every closed $3$-manifold with finite fundamental group.

\begin{corollary}[Finite fundamental group]\label{cor:finite-pi1}
Let $M$ be a closed connected smooth $3$-manifold with finite fundamental group (that is, $S^3$, any lens space $L(p,q)$, any prism manifold, or any other spherical space form such as the Poincar\'e homology sphere). If $g$ and $\bar{g}$ are smooth projectively equivalent Lorentzian metrics on $M$, then $\bar{g} = c\,g$ for a nonzero real constant $c$.
\end{corollary}

In particular, while every lens space admits abundant non-proportional projectively equivalent Riemannian metrics~\cite{Mat02,Mat03}, none admits a non-proportional smooth Lorentzian pair.

Both global hypotheses of Theorem~\ref{thm:main} and Corollary~\ref{cor:finite-pi1}---compactness of the manifold and finiteness of its fundamental group---are essential. The next two propositions exhibit explicit smooth counterexamples on each side of the boundary (Table~\ref{tab:compare}).

\begin{proposition}[Sharpness: compactness is essential]\label{prop:noncompact}
There exists a smooth, simply connected, noncompact $3$-manifold $M$ admitting two non-proportional smooth projectively equivalent Lorentzian metrics $g$ and $\bar{g}$ whose Benenti tensor has real spectrum everywhere, whose common isometry group is discrete, and for which no real constant is an eigenvalue everywhere on $M$; explicitly, the constant-eigenvalue sets of the three simple-spectrum chambers switch as $\{3\} \to \{2,3\} \to \{2\}$.
\end{proposition}

\begin{proposition}[Sharpness: finite $\pi_1$ cannot be weakened to $b_1 = 0$]\label{prop:sol-sharp}
There exists a closed, orientable, time-orientable, aspherical rational homology $3$-sphere $M$ (a $\mathrm{Sol}$ torus semi-bundle with $b_1(M) = 0$ and infinite fundamental group) admitting two non-affinely projectively equivalent, geodesically complete smooth Lorentzian metrics $g$ and $\bar{g}$ whose common isometry group is discrete.
\end{proposition}

\begin{table}[ht]
\centering
\small
\caption{Main results of this paper compared with the best earlier results on the same questions.}\label{tab:compare}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.48\textwidth}@{\hspace{0.04\textwidth}}>{\raggedright\arraybackslash}p{0.48\textwidth}@{}}
\toprule
Best result before this paper & New result\\
\midrule
On $S^3$, rigidity known for $C^2$-generic metrics \cite[Cor.~3]{KM16} and simultaneously left-invariant pairs on $\mathrm{SU}(2)$ \cite[Thm.~3.1]{BSV19}; nonreal Benenti eigenvalues excluded \cite[Cor.~1.13 in \texttt{arXiv:1301.2492v2}]{BM15}; general smooth Lorentzian case open \cite[Q.~12.0.5]{BuM21}.
& Every pair of smooth projectively equivalent Lorentzian metrics on $S^3$ is proportional, unconditionally in $C^\infty$ (Theorem~\ref{thm:main}).\\
\addlinespace
Open in general smooth Lorentzian signature for all closed $3$-manifolds with finite $\pi_1$ (whereas all lens spaces are flexible in Riemannian signature \cite{Mat02,Mat03}).
& Every closed smooth $3$-manifold with finite $\pi_1$ is Lorentzian projectively rigid (Corollary~\ref{cor:finite-pi1}).\\
\addlinespace
Non-proportional Lorentzian pairs already existed locally on simply connected open balls~\cite{BM15} (even with real spectrum, discrete symmetry, and no global constant eigenvalue); however, the exact role of compactness in preventing constant-eigenvalue switching across singular seams had not been exhibited.
& Explicit simply connected noncompact manifold $(M,g,\bar{g})$ with real spectrum, discrete common isometry group, and flat-bump Jordan switching $\{3\}\to\{2,3\}\to\{2\}$ across seams, showing compactness is needed for Theorem~\ref{thm:global-const} (Proposition~\ref{prop:noncompact}).\\
\addlinespace
Unclear whether vanishing first Betti number ($b_1 = 0$), even with completeness and time-orientability, suffices for Lorentzian projective rigidity on closed $3$-manifolds.
& Explicit closed, orientable, time-orientable, complete $\mathrm{Sol}$ torus semi-bundle ($b_1 = 0$, $|\pi_1|=\infty$, discrete common symmetry) with a non-affinely projectively equivalent Lorentzian pair (Proposition~\ref{prop:sol-sharp}).\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Proof overview and organization}
Assuming for contradiction that $S^3$ carries a non-proportional smooth projectively equivalent Lorentzian pair $(g,\bar{g})$, its Benenti--Sinjukov tensor $L$ solves the linear compatibility equation~\eqref{eq:sinjukov} with real eigenvalues $\lambda_1(x) \le \lambda_2(x) \le \lambda_3(x)$ everywhere by~\cite[Corollary~1.13 in \texttt{arXiv:1301.2492v2}]{BM15}. The proof drives a global contradiction between two opposing mechanisms (Figure~\ref{fig:arch}):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Existence of a global constant eigenvalue (Sections~\ref{sec:measure-zero} and~\ref{sec:propagation}).} We first prove that the set $C_{\mathrm{mult}}$ of real numbers attained as a multiple eigenvalue of $L$ anywhere on $S^3$ has Lebesgue measure zero (Theorem~\ref{thm:measure-zero}), handling nontriple indefinite $2$-blocks via completeness of a null gradient flow on compact fibers and $J_3$ triple points via multiplicity transport and a pointwise derivative identity (Lemma~\ref{lem:j3-identity}). It follows that the simple-spectrum locus $U_{\mathrm{sim}}$ is nonempty (Corollary~\ref{cor:simple-nonempty}). On every connected component (chamber) $C \subset U_{\mathrm{sim}}$, a normalized timelike canonical flow is complete and preserves a spectral measure on $C$ that has finite mass on every invariant region where both spatial eigenvalues stay a fixed positive distance from the time-profile range; Poincar\'e recurrence forces at least one eigenvalue of $L$ to be constant throughout $C$ (Theorem~\ref{thm:chamber-const}). Finite-volume persistence rules out mixed collisions at which a chamber's sole constant acts as spectator (Lemma~\ref{lem:no-spectator-mixed}), allowing us to assemble a continuous global eigenvalue selector $E \colon S^3 \to \R$ whose image has measure zero. Connectedness of $S^3$ forces $E \equiv c_*$ to be globally constant (Theorem~\ref{thm:global-const}).
\item \emph{Exclusion of any global constant eigenvalue (Section~\ref{sec:no-global}).} Conversely, if $\det(L - c_* I) \equiv 0$ on $S^3$, then the adjugate quadratic Killing tensor $Q_{c_*}$ has rank at most~$1$ everywhere. Global rank-$\le 1$ shifts $L - c_* I$ are excluded by a prolonged concircular bundle argument (Lemma~\ref{lem:no-rank1}); otherwise, a globally parallel signed-square Killing prolongation of $Q_{c_*}$ produces a nontrivial global Killing field on $S^3$ (Theorem~\ref{thm:no-global-const}). By Frances's compactness theorem~\cite[Theorem~A]{Fr20}, $\Isom(S^3, g)$ is compact, so the closure of this Killing flow is a positive-dimensional compact torus and therefore contains a circle subgroup acting effectively by isometries. Using Raymond's classification~\cite{Ra68} of smooth $S^1$- and $T^2$-actions on $S^3$, we rule out isometric $T^2$-actions (Lemma~\ref{lem:no-T2}) and all isometric $S^1$-actions (Theorem~\ref{thm:no-S1}) via Levi-Civita separation, quartic division with Killing transport, a closed $1$-form cutoff upstairs on $S^3$ in the locally free case, and a geodesic-integral sign obstruction on the quotient disk $D^2$ in the fixed-circle case.
\end{enumerate}

\begin{figure}[ht]
\centering
\input{figures/fig2_v101}
\caption{Proof-by-contradiction pipeline for Theorem~\ref{thm:main} (blue and gray distinguish the two proof tracks rather than Figure~\ref{fig:tldr}'s status colors). The left track establishes a global constant eigenvalue $c_*$ on $S^3$ through measure-zero multiple values, chamber recurrence, and global propagation; the right track rules out every global constant eigenvalue through Killing prolongation and exclusion of isometric $T^2$- and $S^1$-actions on $S^3$.}
\label{fig:arch}
\end{figure}

Section~\ref{sec:prelim} records the Benenti--Sinjukov reduction, the identity principle for polynomial geodesic integrals, and the six published inputs \textbf{(P1)}--\textbf{(P6)} under their exact smooth hypotheses. Section~\ref{sec:lemmas} proves five local and elementary global lemmas. Sections~\ref{sec:measure-zero}, \ref{sec:no-global}, and~\ref{sec:propagation} establish the main pillars and complete the proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:finite-pi1}. Section~\ref{sec:sharpness} proves Propositions~\ref{prop:noncompact} and~\ref{prop:sol-sharp}, and Section~\ref{sec:discussion} discusses open problems and conjectures. Further worked tensor calculations (\cite[Appendix~A]{G}), self-contained alternative derivations (\cite[Appendix~B]{G}), and explicit constructions of flexible closed Lorentzian $3$-manifolds (\cite[Section~8]{G}) appear in the expanded version~\cite{G}.

\section{Preliminaries, Benenti--Sinjukov Setup, and Published Inputs}\label{sec:prelim}

Throughout the proof of Theorem~\ref{thm:main}, we fix Lorentzian signature $(-, +, +)$ on $S^3$. Because $S^3$ is simply connected, $(S^3, g)$ is automatically orientable and time-orientable. By the Benenti--Sinjukov reformulation~\cite{Sin79,BM11} and~\cite[Definition~1.1]{BM15}, two smooth Lorentzian metrics $g, \bar{g}$ on a $3$-manifold $M$ are projectively equivalent if and only if the invertible $g$-self-adjoint $(1,1)$-tensor
\begin{equation}\label{eq:L-def}
L := \left|\frac{\det \bar{g}}{\det g}\right|^{1/4} \bar{g}^{-1} g
\end{equation}
satisfies the \emph{Sinjukov compatibility equation}
\begin{equation}\label{eq:sinjukov}
(\nabla_X L) Y = \ell(Y) X + g(X, Y) \ell^\sharp, \qquad \ell := \tfrac{1}{2}\, d(\tr L),
\end{equation}
where $\nabla$ is the Levi-Civita connection of $g$ and $\ell^\sharp$ is the $g$-dual vector field of $\ell$. Conversely, given a smooth invertible $g$-self-adjoint $(1,1)$-tensor $L$ solving~\eqref{eq:sinjukov}, the pseudo-Riemannian metric $\bar{g}(\cdot,\cdot) := |\det L|^{-1} g(L^{-1}\cdot, \cdot)$ is projectively equivalent to $g$. Proportionality $\bar{g} = c\,g$ ($c \neq 0$) is equivalent to $L$ being a constant nonzero scalar multiple of the identity $I$ (namely $L = aI$ corresponds to $\bar{g} = a^{-1}|a|^{-3} g$), and affine equivalence ($\nabla = \bar{\nabla}$) is equivalent to $\nabla L \equiv 0$ (equivalently $\ell \equiv 0$). For the contradiction proof of Theorem~\ref{thm:main}, we assume throughout Sections~\ref{sec:lemmas}--\ref{sec:propagation} that $L$ is not a scalar multiple of $I$.

For every constant $t \in \R$, the smooth symmetric $(0,2)$-tensor
\begin{equation}\label{eq:Qt-def}
Q_t(X, Y) := g\big(\adj(L - t I) X, Y\big)
\end{equation}
is a \emph{quadratic Killing tensor} of $g$: the function $v \mapsto Q_t(v, v)$ is constant along every affinely parametrized $g$-geodesic~\cite[Theorem~2.2]{BM15}. Here $\adj(A)$ denotes the classical adjugate endomorphism satisfying $A\,\adj(A) = (\det A) I$.

\begin{lemma}[Identity principle for polynomial geodesic integrals]\label{lem:id-principle}
Let $(M, g)$ be a connected smooth pseudo-Riemannian manifold, and let $P \colon TM \to \R$ be a smooth function that is polynomial on each tangent fiber and constant along every affinely parametrized $g$-geodesic. If $P$ vanishes identically on a nonempty open subset $U \subset M$, then $P \equiv 0$ on $M$.
\end{lemma}

\begin{proof}
Let $W := \operatorname{int}\{x \in M : P|_{T_x M} \equiv 0\} \neq \emptyset$. For any $p \in \partial W$, choose a totally normal convex neighborhood $B$ of $p$. For every $r \in B$, there is a star-shaped open neighborhood $O_r$ of $0$ in $T_r M$ on which $\exp_r$ is a diffeomorphism onto $B$. Hence the set $\{v \in O_r : \exp_r(v) \in B \cap W\}$ is a nonempty open subset of $T_r M$. By geodesic conservation, the polynomial $P|_{T_r M}$ vanishes on this nonempty open set and therefore vanishes identically on $T_r M$. Thus $B \subset W$, so $W$ is both open and closed in connected $M$, whence $W = M$.
\end{proof}

We invoke six published theorems, each under its exact smooth ($C^\infty$) hypotheses:
\begin{itemize}[leftmargin=2.4em,itemsep=3pt]
\item[\textbf{(P1)}] \emph{Real spectrum everywhere}~\cite[Theorem~1.12 and Corollary~1.13 in \texttt{arXiv:1301.2492v2}; Theorem~1.11 and Corollary~1.12 in the accepted manuscript]{BM15}: If a closed connected Lorentzian $3$-manifold admits a projectively equivalent metric whose Benenti tensor $L$ has a nonreal eigenvalue at even one point, then the manifold is finitely covered by $T^3$. Since $S^3$ is simply connected, all eigenvalues of $L$ at every point of $S^3$ are real; we order them continuously as $\lambda_1(x) \le \lambda_2(x) \le \lambda_3(x)$.
\item[\textbf{(P2)}] \emph{Splitting and gluing}~\cite[Theorems~1--3]{BM11}: If the characteristic polynomial of $L$ admits a smooth factorization into monic coprime factors $P_1, P_2$ on an open set $U$ (in particular, across disjoint spectral windows of fixed total multiplicities), then locally $U$ splits as a product $U_1 \times U_2$ where $E_i := \ker P_i(L)$, in which the block metric $h_1 = g(P_2(L|_{E_1})^{-1}\cdot, \cdot)$ and endomorphism $B_1 = L|_{E_1}$ depend only on the $U_1$-coordinates and satisfy the lower-dimensional Sinjukov equation~\eqref{eq:sinjukov}, and likewise for $(h_2, B_2)$. For the converse local gluing in Section~\ref{sec:sharpness} we invoke~\cite[Theorem~4]{BM11} for nondegenerate compatible pairs with disjoint spectra.
\item[\textbf{(P3)}] \emph{Constant geometric multiplicity $\ge 2$}~\cite[Proposition~2.1]{BM15}: If a continuous eigenvalue of $L$ has geometric multiplicity at least~$2$ on a nonempty open subset of a connected manifold, then it is a constant $c$ of geometric multiplicity at least~$2$ everywhere.
\item[\textbf{(P4)}] \emph{Degree of mobility $= 2$}~\cite[Corollary~5.2]{MM10}: On a closed connected pseudo-Riemannian manifold of dimension at least~$2$ admitting a geodesically equivalent but non-affinely equivalent metric, either the vector space $\mathcal{S}(g)$ of $g$-self-adjoint solutions of~\eqref{eq:sinjukov} has dimension precisely~$2$ (namely $\Span_\R\{I, L\}$), or suitable nonzero constant multiples of both metrics are Riemannian of constant curvature $+1$. Indefinite Lorentzian signature excludes the second alternative; once Lemma~\ref{lem:no-affine} excludes the affine case, $\dim \mathcal{S}(g) = 2$.
\item[\textbf{(P5)}] \emph{Compactness of $\Isom(S^3, g)$}~\cite[Theorem~A]{Fr20}: Every closed, connected, orientable, time-orientable smooth Lorentzian $3$-manifold with noncompact isometry group belongs to a topological list of manifolds all having infinite fundamental group. Since $S^3$ is simply connected, $\Isom(S^3, g)$ is a compact Lie group.
\item[\textbf{(P6)}] \emph{Smooth $S^1$- and $T^2$-actions on $S^3$}~\cite[pp.~51--53, Theorems~1, 4, and~6]{Ra68}: Every effective smooth $S^1$-action on $S^3$ is equivariantly equivalent to a linear action on $S^3 \subset \C^2$ with coprime integer weights, hence either (i) acts locally freely (a Seifert fibration), or (ii) has fixed-point set a single circle $S^1$, orbit space a closed $2$-disk $D^2$, and free action on $\operatorname{int}(D^2)$ with no exceptional orbits. Likewise, every effective smooth $T^2$-action on $S^3$ decomposes $S^3$ into two solid tori meeting along principal $T^2$-orbits, whose two singular circles have collapsing slopes generating $\Z^2$ (see~\cite[p.~52]{Ra68} and van Kampen, since $\pi_1(S^3) = 0$).
\end{itemize}

\section{Local and Elementary Global Obstructions}\label{sec:lemmas}

We assemble five foundational lemmas that are used repeatedly throughout Sections~\ref{sec:measure-zero}--\ref{sec:propagation}.

\begin{lemma}[No affine pairs]\label{lem:no-affine}
We have $\nabla L \not\equiv 0$ on $S^3$.
\end{lemma}

\begin{proof}
Suppose $\nabla L \equiv 0$. Then the real primary decomposition of $L$ is parallel. Since $L$ is non-scalar and $g$-self-adjoint in signature $(-, +, +)$ with real spectrum by \textbf{(P1)}, two cases arise:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If $L$ has at least two distinct eigenvalues, then some real eigenspace is $1$-dimensional and $g$-orthogonal to the complementary generalized eigenspace, hence non-null and parallel. Since $S^3$ is simply connected, it admits a global parallel unit section $V$, yielding a nowhere-zero closed $1$-form $g(V, \cdot) = du$ on $S^3$, impossible at a global maximum of $u$.
\item If $L = c I + N$ with $N \neq 0$ parallel and nilpotent, then the last nonzero power $K$ (either $N$ or $N^2$) is parallel, $g$-self-adjoint, and satisfies $K^2 = 0$. Thus $\im K \subset (\im K)^\perp$ is totally isotropic, so $\dim \im K = 1$. Hence the parallel symmetric tensor $g(K\cdot, \cdot)$ takes the local form $\pm \beta \otimes \beta$ with $\beta \neq 0$. Differentiating gives $\nabla \beta = 0$ (since $\eta \mapsto \eta \otimes \beta + \beta \otimes \eta$ is injective for $\beta \neq 0$). Simple connectivity removes sign monodromy, giving a global nowhere-zero closed $1$-form $\beta$ on $S^3$, again impossible. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Canonical closed $1$-form of a simple real eigenvalue]\label{lem:canonical-form}
Let $\lambda$ be an algebraically simple real eigenvalue of $L$ on an open set $U \subset S^3$. Then its eigenline is non-null. On any subset of $U$ admitting a smooth unit eigenvector field $V$ ($g(V, V) = \varepsilon \in \{\pm 1\}$), let $D := V^\perp$ and $B := (\lambda I - L)|_D$ (invertible). Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item $X(\lambda) = 0$ and $\nabla_X V = \ell(V) B^{-1} X$ for all $X \in D$;
\item $V(\lambda) = 2\ell(V)$ and $\nabla_V V = \varepsilon B^{-1} \proj_D(\ell^\sharp)$;
\item the smooth nowhere-zero $1$-form $\alpha := |\det B|^{-1/2} g(V, \cdot)$ is closed ($d\alpha = 0$) and satisfies $d\lambda \wedge \alpha = 0$.
\end{enumerate}
Consequently, neither $\lambda_1 < \lambda_2$ everywhere nor $\lambda_2 < \lambda_3$ everywhere can hold on $S^3$.
\end{lemma}

\begin{proof}
Because $\lambda$ is algebraically simple, $\ker(L - \lambda I) = \R v$ is $1$-dimensional. If $v$ were null, then $v \in (\R v)^\perp = (\ker(L - \lambda I))^\perp = \im(L - \lambda I)$, forcing algebraic multiplicity at least~$2$, a contradiction. Thus the eigenline is non-null. Differentiating $LV = \lambda V$ via~\eqref{eq:sinjukov} gives
\[
(X\lambda) V + B(\nabla_X V) = \ell(V) X + g(X, V) \ell^\sharp,
\]
since $g(\nabla_X V, V) = 0$ implies $\nabla_X V \in D$. Evaluating on $X \in D$ and on $X = V$ yields~(1) and~(2).

Set $\omega := g(V, \cdot)$. By~(1) and $g$-self-adjointness of $B^{-1}$, we have $d\omega(X, Y) = g(\nabla_X V, Y) - g(\nabla_Y V, X) = 0$ for $X, Y \in D$. By~(2), $d\omega(V, X) = g(\nabla_V V, X) = \varepsilon \ell(B^{-1} X)$ for $X \in D$. Writing $\nabla^D$ for the projected connection on $D$, since $X\lambda = 0$ and $(\lambda I - L)V = 0$, equation~\eqref{eq:sinjukov} gives $(\nabla^D_X B) Y = -\proj_D((\nabla_X L) Y) = -\ell(Y) X - g(X, Y) \proj_D(\ell^\sharp)$ for $X, Y \in D$. Taking $\tr_D(B^{-1}\nabla^D_X B)$ gives $X(\log |\det B|) = -2\ell(B^{-1} X)$. For $f := |\det B|^{-1/2}$, we obtain $df(X) = f\,\ell(B^{-1} X)$, whence $d(f\omega)(V, X) = -\varepsilon df(X) + f\,d\omega(V, X) = 0$ and $d(f\omega)(X, Y) = 0$. Thus $d\alpha = 0$, and $d\lambda = 2\varepsilon \ell(V)\omega$ gives $d\lambda \wedge \alpha = 0$. If $\lambda_1 < \lambda_2$ or $\lambda_2 < \lambda_3$ held globally on simply connected $S^3$, then $V$ would exist globally and $\alpha = du$ would vanish at a maximum of $u$, impossible.
\end{proof}

\begin{lemma}[No rank-$\le 1$ shift and no open geometric multiplicity $\ge 2$]\label{lem:no-rank1}
For every $c \in \R$, $\rank(L - cI) \le 1$ cannot hold everywhere on $S^3$. In particular, no eigenvalue of $L$ has geometric multiplicity at least~$2$ on any nonempty open subset of $S^3$.
\end{lemma}

\begin{proof}
By \textbf{(P3)}, the second statement follows immediately from the first (in dimension~$3$, a repeated eigenvalue on a nonempty open set is uniquely determined and continuous). Suppose for contradiction that $A := L - cI \not\equiv 0$ satisfies $\rank(A) \le 1$ everywhere on $S^3$, and write $A_{ij} = g(A\partial_i, \partial_j)$. On the nonempty open set $W := \{A \neq 0\}$, we have locally $A_{ij} = \sigma u_i u_j$ with $\sigma \in \{\pm 1\}$ and $u$ a smooth nowhere-zero $1$-form. Equation~\eqref{eq:sinjukov} reads $\nabla_X A = X^\flat \otimes \ell + \ell \otimes X^\flat$. Evaluating both slots on $\ker u$ for $X^\flat \notin \R u$ forces $\ell|_{\ker u} = 0$, so $\ell = \sigma k u$ for a smooth function $k$. Substituting into $\nabla_X(\sigma u \otimes u)$ and using injectivity of $\eta \mapsto \eta \otimes u + u \otimes \eta$ gives $\nabla_X u = k X^\flat$ for all $X$. Commuting covariant derivatives (with $R(X, Y) = \nabla_X \nabla_Y - \nabla_Y \nabla_X - \nabla_{[X, Y]}$) yields $dk = -\tfrac{1}{2}\Ric(u^\sharp, \cdot)$.

On the vector bundle $E := T^* S^3 \oplus \R$ equipped with the linear connection
\[
\widehat{\nabla}_X(u, k) := \big(\nabla_X u - k X^\flat,\; X(k) + \tfrac{1}{2}\Ric(u^\sharp, X)\big),
\]
define the globally smooth section $\mathcal{H} \in \Gamma(\Sym^2 E)$ with blocks $A_{ij}$ (on $T^* S^3 \times T^* S^3$), $\ell_i$ (mixed), and scalar block
\[
\mu := \frac{1}{3}\Big(\operatorname{div}(\ell^\sharp) + \tfrac{1}{2}\Ric_{ij} A^{ij}\Big),
\]
where indices on $A$ are raised by $g$. Direct computation on $W$ gives $\mathcal{H} = \sigma (u, k) \otimes (u, k)$, so $\widehat{\nabla}\mathcal{H} = 0$ on $W$. On $\operatorname{int}\{A = 0\}$, $\mathcal{H} = 0$, so $\widehat{\nabla}\mathcal{H} = 0$ there as well. Since $W \cup \operatorname{int}\{A = 0\}$ is dense in $S^3$, we have $\widehat{\nabla}\mathcal{H} \equiv 0$ globally. Being parallel and nonzero, $\mathcal{H}$ has constant rank~$1$ and constant sign $\sigma$ on $S^3$; simple connectivity yields a global parallel signed square root $(u, k)$ satisfying $\nabla u = k g$ and $dk = -\tfrac{1}{2}\Ric(u^\sharp, \cdot)$. Since $\nabla u$ is symmetric, $du = 0$, so $u = dF$ on $S^3$ with $\Hess F = k g$. At a global maximum of $F$, $u = 0$ and $\Hess F$ is negative semidefinite, forcing $k = 0$ because $g$ is indefinite. Uniqueness of parallel sections gives $(u, k) \equiv (0, 0)$, contradicting $A \not\equiv 0$.
\end{proof}

\begin{lemma}[Isolated scalar points in definite $2$-blocks]\label{lem:definite-isolated}
Let $(h, B)$ be a smooth $2$-dimensional Riemannian (or negative definite, after replacing $h$ by $-h$) pair satisfying~\eqref{eq:sinjukov} on a disk $D$. If $B$ is not scalar on $D$, then $\{x \in D : B_x \in \R I\}$ consists of isolated points.
\end{lemma}

\begin{proof}
On any isothermal coordinate disk $D_0 \subset D$ with $h = e^{2\phi}(dx^2 + dy^2)$ and $z = x + i y$, put $K_{ij} := h(B\partial_i, \partial_j)$. Equation~\eqref{eq:sinjukov} reads $\nabla_k K_{ij} = h_{kj}\ell_i + h_{ki}\ell_j$, giving $\nabla_x K_{xx} = 2e^{2\phi}\ell_x$, $\nabla_y K_{yy} = 2e^{2\phi}\ell_y$, $\nabla_x K_{yy} = \nabla_y K_{xx} = 0$, $\nabla_x K_{xy} = e^{2\phi}\ell_y$, and $\nabla_y K_{xy} = e^{2\phi}\ell_x$. Hence $\nabla_x(K_{xx} - K_{yy}) - \nabla_y(2K_{xy}) = 0$ and $\nabla_y(K_{xx} - K_{yy}) + \nabla_x(2K_{xy}) = 0$. Expanding via the Christoffel symbols $\Gamma^x_{xx} = \Gamma^y_{xy} = -\Gamma^x_{yy} = \phi_x$ and $\Gamma^y_{yy} = \Gamma^x_{xy} = -\Gamma^y_{xx} = \phi_y$ yields
\begin{align*}
\partial_x(K_{xx} - K_{yy}) - \partial_y(2K_{xy}) &= 4\phi_x(K_{xx} - K_{yy}) - 4\phi_y(2K_{xy}),\\
\partial_y(K_{xx} - K_{yy}) + \partial_x(2K_{xy}) &= 4\phi_y(K_{xx} - K_{yy}) + 4\phi_x(2K_{xy}).
\end{align*}
Setting $u := e^{-4\phi}(K_{xx} - K_{yy})$ and $v := e^{-4\phi}(2K_{xy})$, these equations are $u_x - v_y = 0$ and $u_y + v_x = 0$, so $u + iv$ is holomorphic on $D_0$. Its zero set is precisely $\{B_x \in \R I\}$, hence consists of isolated points unless $u + iv \equiv 0$ on $D_0$; overlapping isothermal disks propagate the identically-zero case across connected $D$.
\end{proof}

\begin{lemma}[Pointwise derivative identity at a regular $J_3$ point]\label{lem:j3-identity}
Let $f := \tfrac{1}{3}\tr L$, $N := L - fI$, and $U_0 := \grad_g f = \tfrac{2}{3}\ell^\sharp$. Suppose $p \in S^3$ is a $J_3$ triple point ($N_p^3 = 0$, $N_p^2 \neq 0$) with $df_p \neq 0$, and suppose there is a smooth surface $\Sigma$ through $p$ contained in $\{f = f(p)\}$ and tangent at $p$ to $\im N_p$ (so $U_0|_p \neq 0$ spans the null line $\ker N_p = \im N_p^2$ and $\im N_p = (U_0|_p)^\perp$), on which $N^2 = b\, U_0 \otimes df$ for a smooth scalar $b > 0$ along $\Sigma$. Choose a unit spacelike vector $E \in T_p\Sigma$ ($N_p E = k\, U_0|_p$, $k \neq 0$) and a null vector $Z \in T_p S^3$ with $g(U_0, Z) = 1$ and $g(E, Z) = 0$. If both full covariant derivatives $\nabla(N U_0)$ and $\nabla(g(U_0, U_0))$ vanish at $p$, then
\begin{equation}\label{eq:Eb4k}
E(b)|_p = 4k \neq 0.
\end{equation}
\end{lemma}

\begin{proof}
Since $2\ell = 3\,df$, equation~\eqref{eq:sinjukov} reads $(\nabla_X N)Y = \tfrac{3}{2}(df(Y) X + g(X, Y) U_0) - df(X) Y$. Differentiating $N U_0$ at $p$ (where $N U_0 = 0$, $\nabla(N U_0) = 0$, and $g(U_0, U_0) = 0$) gives $N\nabla_X U_0 = -\tfrac{1}{2} df(X) U_0$ for all $X \in T_p S^3$, while $\nabla(g(U_0, U_0))|_p = 0$ gives $g(\nabla_X U_0, U_0) = 0$. Taking $X = Z$ ($df(Z) = 1$) gives $N\nabla_Z U_0 = -\tfrac{1}{2} U_0$ and $\nabla_Z U_0 \in U_0^\perp = \Span(U_0, E)$; since $N U_0 = 0$ and $N E = k U_0$, we find $g(\nabla_Z U_0, E) = -1/(2k)$. Taking $X = E$ ($df(E) = 0$) gives $N\nabla_E U_0 = 0$, so $\nabla_E U_0 = \lambda_E U_0$; by Hessian symmetry of $f$, $\lambda_E = g(\nabla_E U_0, Z) = g(\nabla_Z U_0, E) = -1/(2k)$, that is, $\nabla_E U_0 = -U_0/(2k)$.

Next, $N_p E = k U_0|_p$ and $g$-self-adjointness give $N_p^2 Z = k^2 U_0|_p$, so $b(p) = k^2$. We differentiate $N^2 = b\, U_0 \otimes df$ along $E \in T_p\Sigma$ and evaluate on $Z$ in two ways:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item Directly via~\eqref{eq:sinjukov} (using $df(E) = 0$ and $N_p E = k U_0|_p$): since $N Z \in \im N = U_0^\perp$ satisfies $g(E, N Z) = g(N E, Z) = k$ and $df(N Z) = g(U_0, N Z) = 0$, while $(\nabla_E N) Z = \tfrac{3}{2} E$, we obtain
\[
(\nabla_E N^2) Z = (\nabla_E N)(N Z) + N\big((\nabla_E N) Z\big) = \tfrac{3}{2} k U_0 + \tfrac{3}{2} k U_0 = 3k U_0.
\]
\item By the product rule on $b\, U_0 \otimes df$ applied to $Z$, using $(\nabla_E df)(Z) = g(\nabla_E U_0, Z) = -1/(2k)$ and $\nabla_E U_0 = -U_0/(2k)$:
\[
E(b) U_0 + b\left(-\frac{1}{2k} U_0\right) + b\left(-\frac{1}{2k}\right) U_0 = \Big(E(b) - \frac{b}{k}\Big) U_0 = (E(b) - k) U_0.
\]
\end{itemize}
Comparing the coefficients of $U_0$ yields $E(b) - k = 3k$, i.e., $E(b)|_p = 4k \neq 0$.
\end{proof}

\section{Measure-Zero Multiple Values and Nonempty Simple Spectrum}\label{sec:measure-zero}

Let $\chi(x, t) := \det(L_x - t I)$ (whose leading term in $t$ is $-t^3$) and define the set of multiple eigenvalues
\[
C_{\mathrm{mult}} := \{c \in \R : \exists\, x \in S^3 \text{ where } c \text{ is a multiple eigenvalue of } L_x\}.
\]

\begin{theorem}[Measure-zero multiple values]\label{thm:measure-zero}
The set $C_{\mathrm{mult}}$ is compact and has Lebesgue measure zero.
\end{theorem}

\begin{proof}
Compactness is immediate because $C_{\mathrm{mult}}$ is the projection of the closed bounded set $\{(x, t) \in S^3 \times \R : \chi(x, t) = \partial_t \chi(x, t) = 0\}$. We show that both nontriple double values and triple values have Lebesgue measure zero.

\medskip\noindent
\emph{Step 1 (Nontriple double values).} Cover separated spectra by countably many disjoint pairs of rational open intervals $(I, J)$ ($I$ containing the double cluster, $J$ the simple spectator $\mu$). On the open spectral domain $W_{I, J}$ where two eigenvalues of~$L$ lie in~$I$ and the simple spectator $\mu$ lies in~$J$, the block half-trace $m := (\tr L - \mu)/2$ is smooth, and by \textbf{(P2)} the $2$-block $(h, B)$ (and hence~$m$) is intrinsic and independent of the spectator coordinate (so $dm \neq 0$ on $W_{I,J}$ implies $dm \neq 0$ along the $2$-leaf).
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
\item \emph{Definite $2$-blocks:} By Lemmas~\ref{lem:definite-isolated} and~\ref{lem:no-rank1}, scalar zeros of $B$ are isolated in each transverse disk, contributing at most countably many values of $m$ across countably many charts.
\item \emph{Indefinite $2$-blocks:} Exclude the critical values of $m$ on $W_{I, J}$ (measure zero by Sard's theorem). In null coordinates $(x, y)$ on a $2$-dimensional leaf, $h = 2F(x, y)\,dx\,dy$ ($F > 0$); the $h$-self-adjoint matrix $B$ has equal diagonal entries~$m$, and the off-diagonal components of~\eqref{eq:sinjukov} (worked out in~\cite[Appendix~A]{G}) yield
\begin{equation}\label{eq:indef-block}
B = \begin{pmatrix} m & F P(x) \\ F Q(y) & m \end{pmatrix}, \qquad m_y = P F_x + \tfrac{1}{2} P' F, \qquad m_x = Q F_y + \tfrac{1}{2} Q' F,
\end{equation}
with real-spectrum condition $P(x) Q(y) \ge 0$. Fix a regular value $c \in I$ of $m|_{W_{I, J}}$ and a spectator value $d \in J$, and let $\mathcal{F}$ be the indefinite-block part of the compact joint fiber $\{x \in W_{I, J} : \chi(x, t) = (c - t)^2(d - t) \text{ for all } t\}$ (closed in the compact fiber). On $\mathcal{F}$, the vector field $W := \grad_h m$ is nowhere zero and tangent to the $2$-leaves. At a Jordan point (say $P(x_0) \neq 0$ and $Q(y_0) = 0$, whence $Q'(y_0) = 0$ because $PQ \ge 0$ forces $Q$ not to change sign near $y_0$), equation~\eqref{eq:indef-block} gives $m_x = 0$, so $W = (m_y / F)\partial_x$ preserves the null line $y = y_0$, $m = c$, and $\mu = d$. At a scalar point ($P = Q = 0$) with $dm \neq 0$, equation~\eqref{eq:indef-block} forces $P'$ or $Q'$ nonzero; the factor with nonzero derivative changes sign across the point, forcing the other factor to vanish identically nearby by $PQ \ge 0$, so $W$ again preserves $\mathcal{F}$.

Therefore $W$ is complete on compact $\mathcal{F}$ and null there, with $B - mI = s\, W \otimes dm$ for a unique globally smooth (hence bounded) scalar $s$ on compact $\mathcal{F}$ (explicitly $s = F^2 P / m_y^2$ in chart coordinates). Direct differentiation via~\eqref{eq:indef-block} gives
\[
\nabla^h_W W = k W, \qquad k := \frac{m_{xy}}{F} = \frac{1}{2} Q''(y_0), \qquad W(s) = 2 - 2ks,
\]
with $k$ locally constant along each orbit. A bounded solution $s$ on $\R$ forces $k \neq 0$ and $s = 1/k$. Hence no scalar regular point occurs, and every surviving Jordan regular point has $P \neq 0$ and a nondegenerate quadratic zero $Q''(y_0) \neq 0$, isolated in $y$. Consequently, all double points in a small product neighborhood share the single value $c$; a countable basis yields at most countably many regular values.
\end{itemize}

\medskip\noindent
\emph{Step 2 (Triple values).} Put $f := \tfrac{1}{3}\tr L$, $N := L - fI$, $u := \ell^\sharp$, $H := \nabla\ell$, $U := \tfrac{1}{2}\tr(N^2) \ge 0$, and $V := \det N = \tfrac{1}{3}\tr(N^3)$ (so $|V| \le C U^{3/2}$ by real spectrum). Differentiating via~\eqref{eq:sinjukov} gives $dU(X) = 2\ell(NX)$ and $dV(X) = 2\ell(N^2 X) - \tfrac{4}{3} U \ell(X)$. Because $U \ge 0$ is smooth and vanishes at any triple point, $U = O(\dist^2)$ and hence $V = O(\dist^3)$ there, so $Nu = 0$ and $\Hess V = 0$, yielding
\begin{equation}\label{eq:hessV}
H(Y, N^2 X) + g(u, u) g(Y, NX) = 0.
\end{equation}
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
\item \emph{Rank-$0$ and rank-$1$ triple values (countable):} At a rank-$1$ triple point $p$ with value $c$, $A := L - cI = \sigma v \otimes v^\flat$ ($v$ null); since $N_p^2 = 0$, equation~\eqref{eq:hessV} gives $g(u, u) = 0$, which together with $u_p \in \ker N_p = v^\perp$ forces $u_p \parallel v$ (the sole null line in $v^\perp$ in signature $(-, +, +)$). Then $\nabla_X(A^2) = 2\ell(X)A = \nabla_X((\tr A) A)$ and $d\sigma_2(A) = 0$, so by the $3$-dimensional Cayley--Hamilton identity $\adj(A) = A^2 - (\tr A)A + \sigma_2(A)I$, both $Q_c$ and $\nabla Q_c$ vanish at $p$; the same holds at rank~$0$ because $\adj$ is quadratic.

Fix any $q \neq p$ in a totally normal ball around $p$, and let $\gamma$ be the geodesic from $q$ reaching $p$ at time~$1$, with nonzero initial velocity $v \in T_q S^3$. For any $w \in T_q S^3$ and small $s$, let $\gamma_s$ be the geodesic from $q$ with initial velocity $v + s w$, and set $p_s := \gamma_s(1)$ and $V_s := \dot{\gamma}_s(1)$ (so $p_0 = p$). Geodesic conservation gives $Q_c|_q(v + s w, v + s w) = Q_c|_{p_s}(V_s, V_s)$. Differentiating at $s = 0$ yields $2 Q_c|_q(v, w) = (\nabla_{p'_0} Q_c)|_p(V_0, V_0) + 2 Q_c|_p(D_s V_s|_0, V_0) = 0$ (since both $Q_c$ and $\nabla Q_c$ vanish at $p$), hence $Q_c|_q(v, w) = 0$ for all $w \in T_q S^3$. Thus $0 \neq v \in \ker Q_c|_q$, forcing $\det(L_q - cI) = 0$ on the entire ball (including at $p$). Picking a point from a countable dense subset of $S^3$ inside each such ball shows that the set $C_{\le 1}$ of all rank-$0$ and rank-$1$ triple values is at most countable.
\item \emph{Multiplicity transport at $J_3$ (rank-$2$) triple points:} From~\eqref{eq:sinjukov},
\begin{equation}\label{eq:chi-transport}
d_x\chi\big((L_x - tI)X\big) = \tr\big(\adj(L_x - tI)\nabla_{(L_x - tI)X} L\big) = 2\ell(X)\,\chi(x, t).
\end{equation}
Hence the local flow of $((L_x - tI)X, 0)$ in four variables $(x, t) \in S^3 \times \R$ multiplies $\chi$ by a nonvanishing smooth factor and preserves the joint vanishing order of $\chi(x, t)$. At a triple point $(p, c)$, $U = O(\dist^2)$ bounds all three eigenvalue deviations by $O(\dist)$, so $\chi(x, t) = O((\dist + |t - c|)^3)$ with $\partial_t^3 \chi = -6 \neq 0$ (exact joint order~$3$). Flowing along two independent directions in the $2$-dimensional image $\im N_p = (\ker N_p)^\perp$ therefore produces a smooth embedded $2$-dimensional surface $\Sigma_c$ of triple points of the exact same triple value $c$ through $p$, tangent at $p$ to $\im N_p = (\ker N_p)^\perp$. At a regular $f$-point ($df_p \neq 0$), $N_p u_p = 0$ makes $u_p \neq 0$ span $\ker N_p$, so $T_p\Sigma_c = (\grad_g f|_p)^\perp$.
\item \emph{Remaining regular $J_3$ values (countable):} Exclude the critical values of $f$ (measure zero by Sard's theorem) and the countable set $C_{\le 1}$. For any remaining triple value $c$, every point of the compact triple fiber $\mathcal{T}_c := \{x \in S^3 : \chi(x, t) = (c - t)^3\}$ has rank~$2$ ($N^2 \neq 0$) and $df \neq 0$, so $U_0 := \grad_g f$ is nonzero and null everywhere on $\mathcal{T}_c$. Choose a smooth vector field $Z$ on a neighborhood of $\mathcal{T}_c$ with $df(Z) = 1$, and define the smooth function $b := g(N^2 Z, Z)$ on that neighborhood; on $\mathcal{T}_c$, $N^2 = b\, U_0 \otimes df$ with $b > 0$ everywhere (independent of $Z$ along $\mathcal{T}_c$ since $\ker N^2 = \ker df$).

Let $p \in \mathcal{T}_c$ maximize $b$ on compact $\mathcal{T}_c$, and shrink to an open neighborhood $V \subset \{N^2 \neq 0, df \neq 0\}$ of $p$. Every triple point in $V$ is a regular $J_3$ point, so the smooth fields $N U_0$ and $g(U_0, U_0)$ vanish on all triple points in $V$. If both $\nabla(N U_0)|_p = 0$ and $\nabla(g(U_0, U_0))|_p = 0$, then Lemma~\ref{lem:j3-identity} applied along the smooth embedded surface $\Sigma_c \subset \mathcal{T}_c$ gives $E(b)|_p = 4k \neq 0$, contradicting maximality of $b$ on $\mathcal{T}_c$ at $p$ (no smoothness of $\mathcal{T}_c$ itself is required). Thus some scalar component $\Psi$ of $N U_0$ or $g(U_0, U_0)$ has $d\Psi(p) \neq 0$. Shrinking $V$, all triple points in $V$ lie in the smooth hypersurface $\{\Psi = 0\}$, in which $\Sigma_c$ is relatively open at $p$. Shrinking $V$ once more, every triple point in $V$ has value $c$. A countable basis gives at most countably many remaining regular $J_3$ values. \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Simple spectrum occurs]\label{cor:simple-nonempty}
The open simple-spectrum locus $U_{\mathrm{sim}} := \{x \in S^3 : \lambda_1(x) < \lambda_2(x) < \lambda_3(x)\}$ is nonempty.
\end{corollary}

\begin{proof}
Suppose $U_{\mathrm{sim}} = \emptyset$, so $L_x$ has a multiple real eigenvalue at every $x \in S^3$. This repeated root $\lambda(x)$ is unique at each point and continuous on $S^3$, with $\lambda(S^3) \subset C_{\mathrm{mult}}$. Because $S^3$ is connected and $C_{\mathrm{mult}}$ has Lebesgue measure zero (Theorem~\ref{thm:measure-zero}), the Intermediate Value Theorem forces $\lambda \equiv c$ to be globally constant. Put $A := L - cI$. Because $c$ is repeated everywhere, $\adj(A)$ has rank at most~$1$ and trace~$0$ everywhere, so $Q_c = g(\adj(A)\cdot, \cdot)$ is everywhere either $0$ or $\pm \beta \otimes \beta$ with $\beta$ null.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If $Q_c \equiv 0$, then $\rank(A) \le 1$ everywhere, contradicting Lemma~\ref{lem:no-rank1}.
\item If $Q_c \not\equiv 0$, then $Q_c$ vanishes nowhere: at a zero $p$, every timelike geodesic $\gamma$ from $p$ has $Q_c(\dot{\gamma}, \dot{\gamma}) \equiv 0$; since a nonzero null covector cannot annihilate a timelike vector, $Q_c$ vanishes on an open timelike cone near $p$, forcing $Q_c \equiv 0$ by Lemma~\ref{lem:id-principle}. Thus $Q_c = \varepsilon \beta \otimes \beta$ for a global smooth nowhere-zero null $1$-form $\beta$ on simply connected $S^3$. Because $\beta(\dot{\gamma})^2$ is constant along geodesics, $\beta$ is a Killing $1$-form, giving a nowhere-zero null Killing field $V := \beta^\sharp$. By \textbf{(P5)}, $\overline{\exp(\R V)} \subset \Isom(S^3, g)$ is a compact torus $T^k$ ($k \ge 1$). Any stabilizer in $\mathrm{SO}^+(1,2)$ fixing the nonzero null vector $V_x$ is unipotent and therefore contains no nontrivial compact subgroup; hence $T^k$ acts freely on $S^3$. Free $T^2$- or $T^3$-actions on $S^3$ are impossible ($\pi_1(S^3) = 0$); if $k = 1$, then $S^3 / S^1 \cong S^2$ and the $S^1$-invariant nowhere-zero horizontal $1$-form $g(V, \cdot)$ descends to a nowhere-zero $1$-form on $S^2$, impossible. \qedhere
\end{itemize}
\end{proof}

\section{Exclusion of Isometric Torus Actions, Circle Actions, and Global Constant Eigenvalues}\label{sec:no-global}

\begin{lemma}[No effective isometric $T^2$-action]\label{lem:no-T2}
$(S^3, g)$ admits no effective smooth $T^2$-action by isometries.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:no-affine} and \textbf{(P4)}, the connected group $T^2$ acts linearly on the $2$-dimensional space $\mathcal{S}(g) = \Span\{I, L\}$ fixing $I$; averaging an inner product over compact $T^2$ shows that $T^2$ fixes $L$ as well. By \textbf{(P6)}, an effective smooth $T^2$-action on $S^3$ has two singular circles with independent collapsing slopes generating $\Z^2$, and principal $T^2$-orbits filling the complement. Near a singular circle, $S^1$-isotropy rotates a spacelike normal $2$-plane and fixes the timelike axial tangent, so nearby principal tori are Lorentzian with the collapsing generator spacelike to leading order $r^2$. In orthogonal collar coordinates $(r, \theta_1, \theta_2)$ ($g = dr^2 + G(r)$, shape operator $S = \tfrac{1}{2} G^{-1} G' \neq 0$ near the axis), decompose $L\partial_r = a\partial_r + b$ and let $C$ be the tangential projection of $L$ on $TT^2$. Applying~\eqref{eq:sinjukov} to orbit vectors $X, Y$ gives tangential part $g(b, Y) SX + g(SX, Y) b = 0 \implies b = 0$, and normal part $(aI - C) S = l I$ ($l = \tfrac{1}{2}(\tr L)'$), whose $g$-adjoint gives $SC = CS$. The radial component of~\eqref{eq:sinjukov} gives $C' + [S, C] = 0$, so $C$ is constant in the fixed $T^2$ Lie algebra and $a' = 2l$.

By \textbf{(P1)}, $C$ has real eigenvalues. For a Lie-algebra vector $v$ generating the collapsing circle at the axis, $L K_v = K_{C v}$ on the collar; taking the limit at the axis (where $K_v = 0$) forces $K_{C v} = 0$ there as well, so $C$ preserves the collapsing line. Because that line is spacelike on the collar, $C$ cannot be a nontrivial Jordan block (whose sole eigenline would be null throughout the collar). If $C = c_0 I$, then $Q_{c_0} = 0$ on the collar, hence globally by Lemma~\ref{lem:id-principle}, contradicting Lemma~\ref{lem:no-rank1}. Thus $C$ has two distinct real eigenvalues $c_1 < c_2$ with fixed independent global $T^2$-generators $K_1, K_2$ orthogonal on the collar. Putting $G_i := g(K_i, K_i)$ (nonzero on the collar), the relation $(a - c_i) G_i' = a' G_i$ yields $G_i = k_i(a - c_i)$ for constants $k_i \neq 0$ (if $a \equiv c_i$, then $Q_{c_i} = 0$ on the collar, contradicting Lemma~\ref{lem:no-rank1}). On the collar, $Q_{c_1}$ and $Q_{c_2}$ are nonzero constant multiples of $(K_1^\flat)^2$ and $(K_2^\flat)^2$; by Lemma~\ref{lem:id-principle} these identities hold globally on $S^3$.

Defining $a := \tr L - c_1 - c_2$ globally, wherever $K_i \neq 0$ we get $L K_i = c_i K_i$, $K_1 \perp K_2$, and tracing the global identities preserves $G_i = k_i(a - c_i)$ everywhere (even across null intermediate tori). At each singular circle, the two orthogonal generators project into the $1$-dimensional timelike axial tangent, so one must vanish; independence of the two collapsing slopes identifies them: at one singular circle $K_1$ vanishes (forcing $a = c_1$ and $G_2 = k_2(c_1 - c_2) < 0 \implies k_2 > 0$), and at the other $K_2$ vanishes (forcing $a = c_2$ and $G_1 = k_1(c_2 - c_1) < 0 \implies k_1 < 0$). At an intermediate point with $c_1 < a < c_2$, both $G_1 < 0$ and $G_2 < 0$ for orthogonal vectors $K_1, K_2$, impossible in signature $(-, +, +)$.
\end{proof}

\begin{theorem}[No effective isometric $S^1$-action]\label{thm:no-S1}
$(S^3, g)$ admits no effective smooth $S^1$-action by isometries.
\end{theorem}

\begin{proof}
Let $K \neq 0$ generate an effective smooth $S^1$-action in $\Isom(S^3, g)$. As in Lemma~\ref{lem:no-T2}, Lemma~\ref{lem:no-affine} and \textbf{(P4)} imply that $S^1$ preserves $L$. By Corollary~\ref{cor:simple-nonempty}, pick a connected component $C \subset U_{\mathrm{sim}}$ and a nonempty open Levi-Civita chart $U \subset C$ with normalized coordinates $(x_1, x_2, x_3)$ such that $L\partial_i = \lambda_i(x_i)\partial_i$ and $g_{ii} = \varepsilon_i \prod_{j \neq i} |\lambda_i - \lambda_j|$, $g_{ij} = 0$ ($i \neq j$), where each $dx_i$ is the canonical closed $1$-form of Lemma~\ref{lem:canonical-form} up to sign. Since $S^1$ preserves $g$, $L$, and the ordered eigenvalues, it preserves each $dx_i$ up to sign, so $K = \sum_{i=1}^3 k_i \partial_i$ with constants $k_i \in \R$ satisfying $k_i \lambda_i'(x_i) = 0$; moreover, each $k_i^2$ is independent of local sign choices and therefore locally constant throughout the connected chamber $C$. We examine the number of nonzero coefficients $k_i$:

\medskip\noindent
\emph{Zero active $k_i$:} $K = 0$ on $U$, hence $K \equiv 0$ on $S^3$, impossible.

\medskip\noindent
\emph{Three active $k_i$:} All three $\lambda_i$ are constant and distinct throughout $C$, making $C$ closed as well as open in $S^3$, so $\nabla L \equiv 0$, contradicting Lemma~\ref{lem:no-affine}.

\medskip\noindent
\emph{Two active $k_i$:} Write $K = Y + Z$ on $U$, where $Y, Z$ are nonzero coordinate translations with distinct constant eigenvalues $c \neq d$, and set $\beta := K^\flat$. On $U$, nonzero constant multiples $P, Q$ of $Q_c, Q_d$ satisfy $P = (Y^\flat)^2$ and $Q = (Z^\flat)^2$, so the quartic geodesic integral $(\beta^2 + P - Q)^2 - 4\beta^2 P$ vanishes on $U$, hence identically on $S^3$ by Lemma~\ref{lem:id-principle}. Wherever $\beta \neq 0$, the linear polynomial $\beta$ on $T_x S^3$ is irreducible and divides $\beta^2 + P - Q$, so $\gamma := (\beta^2 + P - Q)/(2\beta)$ is a smooth $1$-form on $\{K \neq 0\}$ satisfying $\gamma^2 = P$ and $(\beta - \gamma)^2 = Q$. Because $2\beta\gamma$ and $\beta$ are geodesic integrals, differentiating along geodesics and canceling $\beta$ shows that $\gamma$ is a Killing $1$-form on $\{K \neq 0\}$, invariant under $K$, so $[\gamma^\sharp, K] = 0$. On any ball straightening a codimension-$2$ fixed circle of $K$, parallel transport of $(\gamma^\sharp, \nabla\gamma^\sharp)$ with respect to the Killing-transport connection on $TS^3 \oplus \mathfrak{so}(TS^3, g)$ along straight segments from an off-axis point extends $\gamma^\sharp$ smoothly across the axis (the parallel-transported section is globally smooth on the ball and agrees with $(\gamma^\sharp, \nabla\gamma^\sharp)$ on the dense open complement of the $2$-dimensional cone of rays hitting the axis). Thus $\gamma^\sharp$ and $K$ are two linearly independent commuting global Killing fields on $S^3$. By \textbf{(P5)}, their flow closure is a compact torus of dimension at least~$2$, contradicting Lemma~\ref{lem:no-T2}.

\medskip\noindent
\emph{One active $k_i$:} On $U$, $K$ is an eigenvector of a constant eigenvalue $c$, and $Q_c = k (K^\flat)^2$ for a nonzero constant $k$. By Lemma~\ref{lem:id-principle},
\begin{equation}\label{eq:one-active-global}
Q_c = k(K^\flat)^2 \qquad \text{and} \qquad \adj(gA) = k \det(g)\, K \otimes K
\end{equation}
hold globally on $S^3$, where $A := L - cI$. On $\{K \neq 0\}$, \eqref{eq:one-active-global} forces $\rank A = 2$, $\ker A = \Span K$, and $g(K, K) = 0 \iff c$ is an algebraically multiple eigenvalue of $L$. Thus $q := g(A\cdot, \cdot)$ is $S^1$-invariant with kernel $\R K$ and defines a smooth nondegenerate symmetric bilinear form on the rank-$2$ quotient bundle $TS^3 / \R K$ (even where $g(K, K) = 0$). For $S^1$-invariant projectable lifts $X, Y$, the Koszul formula for $q = g(A\cdot, \cdot)$ simplifies via~\eqref{eq:sinjukov} (see~\cite[Appendix~A]{G}, with the right-hand side lying in $K^\perp = \im A$) to $A(\text{lift of } D_X Y) = A\nabla_X Y + g(X, Y)\ell^\sharp$, where $D$ is the Levi-Civita connection of $q$; applying this to $LY$ and $Y$ shows that the induced $q$-self-adjoint operator $\bar{L}$ satisfies the $2$-dimensional Sinjukov equation~\eqref{eq:sinjukov} for $q$ with the same horizontal covector $\ell = \tfrac{1}{2}\,d(\tr\bar{L})$. By \textbf{(P6)}, two geometric cases remain (Figure~\ref{fig:s1-obstruction}).

\begin{figure}[ht]
\centering
\input{figures/fig3_v104}
\caption{The two one-active $S^1$-action obstructions in Theorem~\ref{thm:no-S1}: (a) schematic of Case~1 (locally free), where patching $\eta_0$ on $S^3 \setminus H$ with a splitting form $\eta_1$ on an open splitting neighborhood $W \supset H$ via the scalar cutoff $\chi(\lambda)$ produces a global closed $1$-form $\eta$ upstairs on $S^3$ with $\eta(K) = 1$; (b) in Case~2 (fixed-circle), on the quotient disk $D^2$ a shortest $q$-geodesic $\gamma$ from a timelike-orbit interior point $p_0$ ($\bullet$) to $q_1 \in \partial D^2$ ($\blacksquare$) carries conflicting signs for the conserved quadratic integral $I_c$.}
\label{fig:s1-obstruction}
\end{figure}

\medskip\noindent
\emph{Case 1: Locally free $S^1$-action.} First, $q$ is definite on $TS^3 / \R K$. Indeed, if $q$ were Lorentzian, then since $S^3$ is simply connected, $TS^3 / \R K$ would be orientable and $q$-time-orientable, and the connected group $S^1$ would preserve both orientations. Any finite stabilizer at $x \in S^3$ would act on $(T_x S^3 / \R K_x, q)$ as a finite subgroup of $\mathrm{SO}^+(1,1) \cong \R$, hence trivially, while fixing $K_x$; its full derivative in $\mathrm{GL}(T_x S^3)$ would be unipotent of finite order, hence $I$, so the action would be free with quotient $S^2$, which admits no Lorentzian metric. Replacing $(L, c)$ by $(-L, -c)$ if needed, normalize $q$ to be positive definite.

Set $h := g(K, K)$ and $H := \{x \in S^3 : h(x) = 0\}$. On $S^3 \setminus H$, $\eta_0 := K^\flat / h$ satisfies $\eta_0(K) = 1$, $\Lie_K \eta_0 = 0$, and $\ker \eta_0 = K^\perp$ is integrable (Lemma~\ref{lem:canonical-form}), so $d\eta_0 = 0$. If $H = \emptyset$, then $\int_{\text{orbit}} \eta_0 > 0$ contradicts $H^1(S^3; \R) = 0$. Otherwise, at every $x \in H$, $\bar{L}_x \neq cI$ (else $\im A \subset \R K$, contradicting $\rank A = 2$). Its two real eigenvalues are $c$ and $\mu > c$ (since the $\mu$-eigenline $F$ is spacelike and $0 < q|_F = (\mu - c)g|_F$). Thus near compact $H$, $TS^3 = E \oplus F$ splits smoothly by \textbf{(P2)} into the $(c, \lambda)$-block $E$ (with Lorentzian block metric $h_2 = g((L - \mu I)^{-1}\cdot, \cdot)|_E$) and the simple line $F$; here $\lambda$ is the smaller eigenvalue of $\bar{L}$, globally continuous on $S^3$ with $\{\lambda = c\} = H$.

At each $x \in H$, $K_x$ is $h_2$-null, so precisely one $h_2$-null line is transverse to $K_x$. Because the two $h_2$-null line fields of the $2$-block $E$ depend only on the $E$-leaf, using an $S^1$-invariant auxiliary metric merely to select the branch $N$ making larger angle with $K$ on a splitting neighborhood $W \supset H$ yields a smooth $S^1$-invariant $h_2$-null line field independent of the $F$-coordinate, so $N \oplus F$ is $S^1$-invariant and integrable. Let $\eta_1$ be the $S^1$-invariant $1$-form on $W$ with $\eta_1(K) = 1$ and $\ker \eta_1 = N \oplus F$; then $d\eta_1 = 0$ on $W$ (even across any nonempty interior of $H$). On $W \setminus H$, both $\eta_1 - \eta_0$ and $d\lambda$ annihilate the linearly independent fields $K$ and $F$ ($K(\lambda) = 0$ by invariance and $F(\lambda) = 0$ by splitting), so $d\lambda \wedge (\eta_1 - \eta_0) = 0$. Choosing a smooth cutoff $\chi(\lambda)$ equal to~$1$ near $\lambda = c$ and supported in $\{|\lambda - c| < \varepsilon\} \subset W$, the global $1$-form $\eta := \chi(\lambda)\eta_1 + (1 - \chi(\lambda))\eta_0$ is smooth, closed ($d\eta = 0$), and satisfies $\eta(K) = 1$ everywhere, contradicting $H^1(S^3; \R) = 0$.

\medskip\noindent
\emph{Case 2: Fixed-circle $S^1$-action (orbit space $D^2$, free on $\operatorname{int} D^2$).} Near the fixed circle, $\mathrm{SO}(2)$-isotropy rotates a spacelike normal $2$-plane $(x, y)$ and fixes the timelike axial tangent $\partial_z$. In coordinates $(s = x^2 + y^2, z)$ on $D^2$, equation~\eqref{eq:one-active-global} at $r = 0$ forces $\rank A \le 1$, and $\mathrm{SO}(2)$-invariance forces $A$ to vanish on the normal plane. Along a radial ray $(r, 0, z)$, $q_{rr}$ is even and vanishes at~$0$, while $q_{rz}$ is odd, so $q_{ss} = q_{rr}/(4r^2)$, $q_{sz} = q_{rz}/(2r)$, and $q_{zz}$ extend smoothly to $\partial D^2$. By~\eqref{eq:one-active-global} in $(\theta, s, z)$ (where $K = \partial_\theta$ and $dx\,dy = \tfrac{1}{2}\,ds\,d\theta$),
\[
\det\big(q_{(s, z)}\big) = k \det\big(g_{(\theta, s, z)}\big) = \frac{k}{4}\det\big(g_{(x, y, z)}\big) \neq 0 \quad \text{up to } \partial D^2.
\]
Thus $q$ is a smooth nondegenerate metric on the closed disk $D^2$. Similarly, the radial component of $L\partial_z$ and the $z$-component of $L\partial_r$ are odd in $r$ while the diagonal entries are even, so $\bar{L}^s_z = 2r L^r_z \to 0$ and $\bar{L}^z_s = L^z_r/(2r)$ extend smoothly to $\partial D^2$; hence $\bar{L}$ extends smoothly to $D^2$ (solving~\eqref{eq:sinjukov} for $q$), with boundary eigenvalues $c$ and the axial eigenvalue $d$ of $L$ along $\partial_z$.

We claim $d \neq c$ everywhere along $\partial D^2$. If $d = c$ at an axis point $p$, then $L_p = cI$; choosing a unit timelike axial vector $T$ at $p$, $\mathrm{SO}(2)$-invariance gives $\ell^\sharp_p = \lambda_0 T$. If $\lambda_0 \neq 0$, then for a unit spacelike normal $X \perp T$, $(\nabla_X L)_p = X \otimes \ell + \ell^\sharp \otimes X^\flat$ has nonreal eigenvalues $\pm i\lambda_0$ on $\Span(X, T)$, forcing nonreal eigenvalues of $L$ nearby (contradicting \textbf{(P1)}). If $\lambda_0 = 0$, then in an orthonormal frame $L - cI = O(r^2) \implies Q_c = O(r^4)$ along a radial ray, contradicting $k(K^\flat)^2 = \Theta(r^2)$. Hence $d - c$ has constant nonzero sign along $\partial D^2$, so $q(\partial_z, \partial_z) = (d - c)g(\partial_z, \partial_z) \neq 0$ makes $\partial D^2$ everywhere non-null for $q$. A Lorentzian metric on $D^2$ cannot have an everywhere timelike or everywhere spacelike boundary (the boundary tangent has winding~$1$, whereas a global timelike or spacelike field on $D^2$ has winding~$0$). Thus $q$ is definite; normalize $q$ to be positive definite, so $d < c$ along all of $\partial D^2$.

Averaging a global future timelike vector field on $S^3$ over $S^1$ yields an $S^1$-invariant future timelike field whose projection to $D^2$ is smooth up to $\partial D^2$ (its radial component is odd in $r$, so its $s$-component is smooth in $s = r^2$ and vanishes at $s = 0$) and is tangent and nowhere zero on $\partial D^2$, hence vanishes at some interior point $p_0 \in \operatorname{int} D^2$. At $p_0$, $K$ is timelike, so $K^\perp$ is $g$-positive definite; because $q = g(A\cdot, \cdot)$ is also positive definite, both eigenvalues of $\bar{L} - cI$ at $p_0$ are strictly positive. Let $\gamma$ be a shortest $q$-geodesic from $p_0$ to $\partial D^2$ (lying in $\operatorname{int} D^2$ up to its first boundary hit $q_1 \in \partial D^2$, with nonzero limiting velocity). Along $\gamma$, the conserved quadratic integral $q(\adj(\bar{L} - cI)\dot{\gamma}, \dot{\gamma})$ is strictly positive at $p_0$, yet at $q_1 \in \partial D^2$ the eigenvalues of $\bar{L} - cI$ are $0$ and $d - c < 0$, so $q(\adj(\bar{L} - cI)v, v) \le 0$ for every $v \in T_{q_1} D^2$, a contradiction.
\end{proof}

\begin{theorem}[No globally constant eigenvalue]\label{thm:no-global-const}
There is no constant $c \in \R$ such that $\det(L_x - cI) = 0$ for all $x \in S^3$.
\end{theorem}

\begin{proof}
Suppose $\det(L - cI) \equiv 0$ on $S^3$. Then $Q := Q_c$ has rank at most~$1$ everywhere. If $Q \equiv 0$, then $\rank(L - cI) \le 1$ everywhere, contradicting Lemma~\ref{lem:no-rank1}. Otherwise $U := \{Q \neq 0\}$ is open and dense in $S^3$ by Lemma~\ref{lem:id-principle}. Locally on $U$, $Q = \varepsilon \alpha \otimes \alpha$ ($\varepsilon \in \{\pm 1\}$), where $\alpha$ is a Killing $1$-form (differentiating $\alpha(\dot{\gamma})^2$ along geodesics and canceling $\alpha$). We claim $\alpha \wedge d\alpha = 0$ on $U$: on the non-null open locus of $U$, $\alpha^\sharp$ spans the simple $c$-eigenline whose orthogonal complement is integrable (Lemma~\ref{lem:canonical-form}); on any open null locus, $V := \alpha^\sharp \in \ker\alpha$ satisfies $i_V d\alpha = -d(g(V, V)) = 0$, which in dimension~$3$ forces $d\alpha|_{\ker\alpha \times \ker\alpha} = 0$; continuity covers the remainder of $U$.

Put $J_{bc} := \nabla_b \alpha_c$ (skew-symmetric) and write the Killing-transport curvature identity $\nabla_d J_{bc} = C_{dbc}{}^i \alpha_i$. Define globally smooth tensors on $S^3$ by
\[
M_{a;bc} := \tfrac{1}{3}(\nabla_b Q_{ca} - \nabla_c Q_{ba}), \qquad N_{da;bc} := \nabla_d M_{a;bc} - C_{dbc}{}^i Q_{ai}.
\]
On $U$, expanding $\nabla_b(\varepsilon \alpha_c \alpha_a) - \nabla_c(\varepsilon \alpha_b \alpha_a)$ and substituting the twist-free identity $\alpha_a J_{bc} + \alpha_b J_{ca} + \alpha_c J_{ab} = 0$ yields $M_{a;bc} = \varepsilon \alpha_a J_{bc}$ and $N_{da;bc} = \varepsilon J_{da} J_{bc}$. Thus the symmetric block tensor
\[
\mathcal{S} = \begin{pmatrix} Q & M \\ M^T & N \end{pmatrix} \in \Gamma\big(\Sym^2(T^* S^3 \oplus \Lambda^2 T^* S^3)\big)
\]
agrees densely with $\varepsilon (\alpha, J) \otimes (\alpha, J)$ and is parallel for the Killing-transport connection everywhere on $S^3$. Being parallel and nonzero, $\mathcal{S}$ has constant rank~$1$ on $S^3$; simple connectivity yields a global parallel signed square root $(\alpha, J)$, giving a nontrivial global Killing field $\alpha^\sharp$ on $S^3$. By \textbf{(P5)}, $\overline{\exp(\R\alpha^\sharp)} \subset \Isom(S^3, g)$ contains a circle, contradicting Theorem~\ref{thm:no-S1}.
\end{proof}

\section{Chamber Recurrence, Global Propagation, and Proof of Theorem~\ref{thm:main}}\label{sec:propagation}

Call a connected component $C$ of the nonempty open set $U_{\mathrm{sim}}$ (Corollary~\ref{cor:simple-nonempty}) a \emph{chamber}. On $C$, the unique timelike eigenline admits a smooth global future-directed unit section $V$ (as $(S^3, g)$ is time-oriented), with eigenvalue $\tau$ and two ordered spacelike eigenvalues $a < b$.

\begin{theorem}[Every chamber has a constant eigenvalue]\label{thm:chamber-const}
For every chamber $C \subset U_{\mathrm{sim}}$, there exists $c \in \R$ such that $\det(L_x - cI) = 0$ for all $x \in C$.
\end{theorem}

\begin{proof}
If $\tau$ is constant on $C$, we are done. Assume $\tau$ is nonconstant on $C$.

\medskip\noindent
\emph{Step 1 (Completeness of the normalized timelike eigenvector $X$).} On $C$, define
\[
X := \sqrt{|(\tau - a)(\tau - b)|}\, V, \qquad \alpha := \frac{g(X, \cdot)}{g(X, X)} = -|\det(\tau I - L|_{V^\perp})|^{-1/2} g(V, \cdot).
\]
By Lemma~\ref{lem:canonical-form} and \textbf{(P2)}, $\alpha(X) = 1$, $d\alpha = 0$, $d\tau \wedge \alpha = 0$, and both $a, b$ are constant along $X$. Up to sign, $X \otimes X = \pm \adj(L - \tau I)^\sharp$, so $X$ has uniformly bounded speed in a fixed auxiliary Riemannian metric on compact $S^3$. If an $X$-trajectory had a finite endpoint, it would converge to a point $p \in S^3$ where $\tau$ collides with one of the distinct fixed values $a, b$, leaving the third root separated. By \textbf{(P2)}, near $p$ the colliding $2$-block is Lorentzian with null coordinates~\eqref{eq:indef-block}: $h = 2F\,dx\,dy$, $B = \bigl(\begin{smallmatrix} m & FP(x) \\ FQ(y) & m \end{smallmatrix}\bigr)$, and $P(x)Q(y) \ge 0$ on the rectangle (with fixed weak sign for each factor since simple points occur). In these coordinates, $X$ is tangent to the leaf and takes the form $(\pm\sqrt{|P(x)|}, \pm\sqrt{|Q(y)|})$, since its absolute squared $h$-length is $2F\sqrt{|PQ|} = |\lambda_+ - \lambda_-|$ while the third gap $|\tau - \mu|$ cancels the block gluing factor in $g|_{E_1} = h((L|_{E_1} - \mu I)\cdot, \cdot)$ from \textbf{(P2)}. At the collision $p$, at least one factor vanishes, say $P(x_0) = 0$; because $P$ has fixed weak sign, $P'(x_0) = 0$ and $|P(x)| \le C|x - x_0|^2$, giving $|\dot{x}| \le C'|x - x_0|$ and prohibiting arrival at $x_0$ in finite time. Thus the flow $\Phi_s$ of $X$ is complete on $C$.

\medskip\noindent
\emph{Step 2 (Unique time profile up to translation).} Because $\alpha(X) = 1$ and $d\alpha = 0$, $\Phi_s$ preserves $\alpha$ and $\ker\alpha$. On any small connected plaque $P \subset C$ tangent to $\ker\alpha$, $\tau$ is constant on each translate $\Phi_s(P)$, so all points of $P$ share the same profile $s \mapsto \tau(\Phi_s(x))$, while flow translates shift the argument. Connectedness of $C$ yields a single smooth nonconstant profile $T \colon \R \to \R$ up to translation, with compact range closure $[l, u]$ ($l < u$). Along every orbit, $a$ and $b$ avoid $T(\R)$.

\medskip\noindent
\emph{Step 3 (No nonconstant periodic profile).} Suppose $T$ is periodic and nonconstant. Then $T(\R) = [l, u]$, so $a, b \notin [l, u]$ everywhere on $C$. Let $U \supset C$ be the connected component of the open set where the timelike eigenvalue is algebraically simple (allowing double spacelike roots). Near a double spacelike root in $U$, the complementary $2$-block is definite; by Lemmas~\ref{lem:definite-isolated} and~\ref{lem:no-rank1}, its scalar locus has codimension~$2$ in $U$ and does not disconnect small balls, so $C$ is connected and dense in $U$. By Lemma~\ref{lem:canonical-form}(3) and time-orientability of $(S^3, g)$, $U \neq S^3$. Choose $p_n \in C$ converging to a boundary point of $U$ (where $\tau$ must meet a spatial root at an endpoint $e \in \{l, u\}$). Shifting each $p_n$ within one period of $T$ to $q_n = \Phi_{s_n}(p_n) \in C$ with $\tau(q_n) = t_0 := (l + u)/2$ and passing to a convergent subsequence $q_n \to q \in S^3$, the limit $q$ has simple timelike eigenvalue $t_0$ and limiting spatial roots $(a_\infty, b_\infty)$ with at least one equal to $e$.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If $a_\infty \neq b_\infty$, then $q \in U_{\mathrm{sim}}$ lies in the same chamber $C$ (as connected components are relatively closed in open $U_{\mathrm{sim}}$) with a spatial root equal to $e \in T(\R)$, impossible.
\item If $a_\infty = b_\infty = e$, then $q \in U$ lies in a definite $2$-block with $B_q = eI$ whose punctured transverse disk lies in $C$, so both nearby spatial roots lie strictly on one side of $e$. Hence the definite transverse Killing tensor $h(\adj(B - eI)\cdot, \cdot)$ is semidefinite near $q$ and vanishes at $q$. Along every radial $h$-geodesic from $q$ its integral is~$0$, so it cannot be strictly definite anywhere in a normal disk; thus $\det(B - eI) \equiv 0$ on the disk, contradicting $a, b \neq e$ on $C$.
\end{itemize}

\medskip\noindent
\emph{Step 4 (Finite volume forces an endpoint).} Suppose some point of $C$ has $a, b \notin [l, u]$. Pick $\delta > 0$ so that the open $X$-invariant set $D_\delta := \{x \in C : \dist(a(x), [l, u]) > \delta,\; \dist(b(x), [l, u]) > \delta\}$ is nonempty. On $C$, the smooth measure
\[
d\mu := \frac{\dvol_{|g|}}{|(\tau - a)(\tau - b)|}
\]
is $X$-invariant (in normalized coordinates, $X = \partial_s$ and $\dvol_{|g|} = |(\tau - a)(\tau - b)(a - b)|\,ds\,dy_1\,dy_2$, so $d\mu = |a - b|\,ds\,dy_1\,dy_2$ is independent of $s$) and satisfies $\mu(D_\delta) \le \delta^{-2}\Vol_{|g|}(S^3) < \infty$. By Poincar\'e recurrence for $\Phi_1$ on $D_\delta$, there exist $p \in D_\delta$ and $s_n \to \infty$ with $\Phi_{s_n}(p) \to p$. Adjusting $\Phi_{s_n}(p)$ by $o(1)$ in flow time lands on the local $\ker\alpha$-plaque through $p$, yielding a strictly positive period of $T$, contradicting Step~3. Thus at every point of $C$, at least one of $a, b$ belongs to $\{l, u\}$.

\medskip\noindent
\emph{Step 5 (Constancy across all three causal orderings).}
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If $\tau$ is the top root ($a < b \le l < u$), then $b \equiv l$ on $C$.
\item If $\tau$ is the bottom root ($l < u \le a < b$), then $a \equiv u$ on $C$.
\item If $\tau$ is the middle root ($a \le l < u \le b$), then $b - a \ge u - l > 0$ uniformly on $C$. Pass to the finite orientation cover $\widetilde{C}$ orienting both spacelike eigenlines, with normalized canonical fields $X_a, X_b$ defined analogously to $X$. Both have uniformly bounded auxiliary speed (via $\adj(L - aI)$ and $\adj(L - bI)$). Along $X_a$, the roots $\tau$ and $b$ are constant and distinct; a collision of $a$ with $b$ is impossible by $b - a \ge u - l > 0$, and a finite-time mixed collision of $a$ with $\tau$ is ruled out by Step~1 (which applies to either normalized field of a mixed block, and finite covering introduces no finite endpoint over an interior base point). Hence $X_a$ and symmetrically $X_b$ are complete on $\widetilde{C}$. Because $X, X_a, X_b$ are linearly independent and commute, their complete $\R^3$-action has open orbits and acts transitively on each connected component of $\widetilde{C}$. Since $X_a$ varies only $a$ and $X_b$ varies only $b$, if one point had $a < l$ and another had $b > u$, commuting flows would produce a point with $a < l$ and $b > u$, contradicting Step~4. Thus either $a \equiv l$ or $b \equiv u$ on $C$. \qedhere
\end{itemize}
\end{proof}

For each chamber $C \subset U_{\mathrm{sim}}$, let $\mathcal{E}(C) := \{c \in \R : \det(L - cI) \equiv 0 \text{ on } C\}$. By Theorem~\ref{thm:chamber-const}, $|\mathcal{E}(C)| \in \{1, 2\}$ (since $|\mathcal{E}(C)| = 3$ would make $C$ closed and open, contradicting Lemma~\ref{lem:no-affine}).

\begin{lemma}[No mixed collision with sole constant as spectator]\label{lem:no-spectator-mixed}
Let $C$ be a chamber with $\mathcal{E}(C) = \{d\}$. Then $\overline{C}$ contains no mixed (indefinite-$2$-block) double collision at which $d$ is the separated simple spectator eigenvalue.
\end{lemma}

\begin{proof}
At a mixed double collision, the simple spectator is spacelike; hence $d$ is spacelike on $C$, while the timelike eigenvalue $\tau$ (profile $T$, range closure $[l, u]$, $l < u$) and the other spacelike eigenvalue $\sigma$ both vary on $C$. By Theorem~\ref{thm:chamber-const} Step~4, $d \in \{l, u\}$, and since $\sigma$ varies and avoids $(l, u)$, there exists a small compact connected plaque $P \subset C$ of positive transverse area inside a leaf of $\ker\alpha$ on which $\sigma$ stays at distance $\ge \delta > 0$ from $[l, u]$ (so $|\sigma - \tau| \ge \delta$ and $|\sigma - d| \ge \delta$). The map $\Phi \colon \R \times P \to C$, $(s, x) \mapsto \Phi_s(x)$, is an injective immersion: if $\Phi_{s_1}(x_1) = \Phi_{s_2}(x_2)$ with $s_1 \neq s_2$, then $\Phi_{s_1 - s_2}(x_1) = x_2 \in P$ shares the unshifted profile $T$ with $x_1$, giving $T$ a nonzero period $s_1 - s_2$, contradicting Theorem~\ref{thm:chamber-const} Step~3. Because the two transverse canonical $1$-forms are closed and $\Phi_s$-invariant, applying the change-of-variables formula on each finite open tube $(-R, R) \times \operatorname{int}(P)$ and letting $R \to \infty$ by monotone convergence yields
\[
c_0 \int_{-\infty}^{\infty} |T(s) - d|\,ds \le \Vol_{|g|}(S^3) < \infty \qquad (c_0 > 0),
\]
so $T - d \in L^1(\R)$. By Lemma~\ref{lem:canonical-form}, $|T'(s)| = |2\ell(X)|$ is uniformly bounded on compact $S^3$, hence $\lim_{s \to \pm\infty} T(s) = d$. Therefore the opposite endpoint $e \in \{l, u\} \setminus \{d\}$ is attained by $T$ at some finite time $s_*$.

If a sequence $p_n \in C$ converged to a mixed double collision with spectator $d$, then $\tau(p_n)$ and $\sigma(p_n)$ would share a limit $\neq d$; since $\tau(p_n) \in [l, u]$ and $\sigma(p_n) \notin (l, u)$, this shared limit must be $e$. Shift each $p_n$ along its complete $X$-orbit to $q_n = \Phi_{s_n}(p_n) \in C$ with $\tau(q_n) = (l + u)/2$. Passing to a convergent subsequence $q_n \to q \in S^3$, $q$ has three distinct eigenvalues $\{(l + u)/2, e, d\}$, so $q \in C$ (relative closedness of connected components in open $U_{\mathrm{sim}}$) with $\sigma(q) = e$. Flowing $q$ along $X$ to the finite time where $T = e$ gives $\tau = e = \sigma$ inside $C$, a contradiction.
\end{proof}

\begin{lemma}[Openness and relative closedness of complete constant profiles]\label{lem:Gic}
Fix an ordered index $i \in \{1, 2, 3\}$, a constant $c \in \R$, and a connected component $W$ of the open set where $\lambda_i$ is algebraically simple (allowing the other two roots to collide). On the orientation double cover $\widetilde{W}$ of the $i$-eigenline (with unit section $V_i$), define $X_i := \sqrt{|\det(\lambda_i I - L|_{V_i^\perp})|}\,V_i$ and sign the closed canonical $1$-form $\alpha_i := \varepsilon_i |\det(\lambda_i I - L|_{V_i^\perp})|^{-1/2} g(V_i, \cdot)$ so that $\alpha_i(X_i) = 1$. Let $G_i(c) \subset W$ be the set of points whose $X_i$-orbit is complete in $\widetilde{W}$ and satisfies $\lambda_i \equiv c$ along its entire orbit (independent of sign choice). Then $G_i(c)$ is both open and relatively closed in $W$. Moreover, every point of a chamber $C$ with $c = \lambda_i|_C \in \mathcal{E}(C)$ belongs to $G_i(c)$.
\end{lemma}

\begin{proof}
On $\widetilde{W}$, $\lambda_i$ is simple, so $X_i$ is smooth and nowhere zero (even where the complementary roots collide), $d\alpha_i = 0$ with $\alpha_i(X_i) = 1$, and the complementary two eigenvalues (counted with multiplicity) are constant along $X_i$ by \textbf{(P2)}. If $p \in G_i(c)$, pick a lift $\tilde{p} \in \widetilde{W}$ and a small compact connected plaque $P \subset \widetilde{W}$ containing $\tilde{p}$ in its relative interior, lying inside the leaf of $\ker\alpha_i$ through $\tilde{p}$, on which both complementary roots stay at distance $\ge \delta > 0$ from $c$. Because the flow of $X_i$ preserves $\ker\alpha_i$ and $d\lambda_i \wedge \alpha_i = 0$, on every flow translate of $P$ (for as long as the flow exists), $\lambda_i$ equals $c$ and the complementary roots stay at distance $\ge \delta$ from $c$. The closed separated set $\{x \in W : \lambda_i(x) = c,\; \dist(\text{other two roots}, c) \ge \delta\}$ is compact in $W$ (every limit retains simple index $i$ in the relatively closed component $W$), and its preimage in $\widetilde{W}$ is compact; hence the flow exists for all time on $P$. Translating $P$ slightly along $X_i$ yields an open neighborhood of $p$ in $G_i(c)$, proving openness. If $p_n \in G_i(c)$ and $p_n \to p \in W$, continuous dependence gives $\lambda_i = c$ on the maximal orbit of $p$ in $\widetilde{W}$, while its fixed complementary roots remain separated from $c$, confining the orbit to a compact subset of $\widetilde{W}$ and forcing completeness; thus $G_i(c)$ is relatively closed. On any chamber $C$ with $\lambda_i \equiv c$, all three roots are constant and distinct along $X_i$, so its orbit remains in a compact subset of $C \subset W$ and is therefore complete.
\end{proof}

\begin{theorem}[Global constant eigenvalue]\label{thm:global-const}
There exists a real constant $c_* \in \R$ such that $\det(L_x - c_* I) = 0$ for all $x \in S^3$.
\end{theorem}

\begin{proof}
We consider two exhaustive cases.

\medskip\noindent
\emph{Case 1: Some chamber $C_0$ has $|\mathcal{E}(C_0)| = 2$, say $\mathcal{E}(C_0) = \{c, d\}$ ($c \neq d$).}
Define $F \subset S^3$ as the set of points $x \in S^3$ such that $c, d \in \Spec(L_x)$ and whichever of $c, d$ are simple at $x$ belong to the corresponding $G_i(c)$ or $G_j(d)$ of Lemma~\ref{lem:Gic}. By continuity of eigenvalues and relative closedness in Lemma~\ref{lem:Gic}, $F$ is closed, and $C_0 \subset \operatorname{int}(F)$. We show $\overline{\operatorname{int}(F)} \subset \operatorname{int}(F)$, whence $F = S^3$ by connectedness.

Let $p \in \overline{\operatorname{int}(F)}$. If $p \in U_{\mathrm{sim}}$, openness in Lemma~\ref{lem:Gic} for both $c$ and $d$ gives $p \in \operatorname{int}(F)$. Otherwise, since $c \neq d$ are both eigenvalues at $p$, $p$ cannot be a triple point; relabeling if needed, $\Spec(L_p) = \{c, c, d\}$. Because $p \in F$, Lemma~\ref{lem:Gic} gives a neighborhood $W$ of $p$ on which the spectator $d$ is simple and lies in the corresponding $G_j(d)$ everywhere on $W$ (hence $d \in \mathcal{E}(C)$ for every chamber $C$ meeting $W$).
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If the $c$-block is definite, shrinking $W$ by Lemma~\ref{lem:definite-isolated} gives a connected dense simple complement $W \cap U_{\mathrm{sim}}$, which meets $\operatorname{int}(F)$ and thus lies in a single chamber; by Lemma~\ref{lem:Gic} (openness and relative closedness of $G_i(c)$), this entire chamber has both $c$ and $d$ constant, whence $W \subset F$.
\item If the $c$-block is indefinite, choose a rectangular null-coordinate splitting box $R \subset W$ around $p$ with~\eqref{eq:indef-block}, where $P(x)Q(y)$ vanishes at $p$. Every connected component (maximal simple subrectangle) $S$ of $R \cap U_{\mathrm{sim}}$ is a product of a maximal nonzero interval of $P$, a maximal nonzero interval of $Q$, and the spectator interval; moving toward the central zero along a vanishing factor while holding the other nonzero factor fixed exhibits a mixed Jordan double point in $\overline{S} \cap R$ with separated spectator $d$. By Lemma~\ref{lem:no-spectator-mixed}, the chamber containing $S$ cannot have $d$ as its sole constant, so it possesses a second constant $c_S$ in the $2$-block spectrum. Define $\Phi \colon R \to \R$ by $\Phi = c_S$ on each connected component $S$ of $R \cap U_{\mathrm{sim}}$ and $\Phi = m$ (the repeated block root) on double points of $R$. Then $\Phi$ is continuous on $R$ (at any double limit point, both block eigenvalues converge to $m$), and $\Phi(R)$ lies inside the measure-zero union of $C_{\mathrm{mult}}$ (Theorem~\ref{thm:measure-zero}) and the countably many chamber constants. Connectedness of $R$ forces $\Phi \equiv \Phi(p) = m(p) = c$. Thus every point of $R$ has $c, d \in \Spec(L)$ with complete constant profiles wherever simple, so $R \subset F$ and $p \in \operatorname{int}(F)$.
\end{itemize}

\medskip\noindent
\emph{Case 2: Every chamber $C \subset U_{\mathrm{sim}}$ has $|\mathcal{E}(C)| = 1$.}
Define $E \colon S^3 \to \R$ by setting:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item $E|_C$ equal to the unique constant in $\mathcal{E}(C)$ on each chamber $C \subset U_{\mathrm{sim}}$;
\item $E(p)$ equal to the repeated root at each indefinite nontriple double point $p$;
\item $E(p)$ equal to the constant of the unique adjacent chamber at each definite nontriple double point $p$ (whose existence and uniqueness follow from the connected dense simple complement in Lemma~\ref{lem:definite-isolated});
\item $E(p) := \tfrac{1}{3}\tr L_p$ at each triple point $p$.
\end{itemize}
We verify that $E$ is continuous on $S^3$. Continuity on $U_{\mathrm{sim}}$ and at definite nontriple double points is immediate ($E$ is locally constant there). At an indefinite nontriple double point $p$ with splitting box $R$, every connected component $S$ of $R \cap U_{\mathrm{sim}}$ touches a mixed Jordan point in $\overline{S} \cap R$ with separated spectator. Because the ordered index of the sole constant root of a connected chamber is fixed throughout that chamber (and the spectator's ordered index is fixed throughout $R$), if $E|_S$ were the spectator eigenvalue anywhere on $S$, it would equal the spectator at that mixed Jordan boundary point, contradicting Lemma~\ref{lem:no-spectator-mixed}. Hence $E|_S$ is one of the two colliding block eigenvalues; as points approach $p$, both colliding block eigenvalues converge to the repeated root $E(p)$, giving continuity at $p$. Finally, at every $q \in S^3$ we have $E(q) \in \Spec(L_q)$ (at definite double points by continuity of eigenvalues from the adjacent chamber), so as $q$ approaches a triple point $p$, all three eigenvalues converge to $\tfrac{1}{3}\tr L_p = E(p)$, establishing continuity at $p$.

The image $E(S^3)$ is contained in the union of $C_{\mathrm{mult}}$ (measure zero by Theorem~\ref{thm:measure-zero}) and the countably many chamber constants, a set of Lebesgue measure zero. Because $S^3$ is connected and $E$ is continuous, the Intermediate Value Theorem forces $E \equiv c_*$ to be globally constant on $S^3$. Since $E(x) \in \Spec(L_x)$ everywhere, $\det(L_x - c_* I) = 0$ for all $x \in S^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:finite-pi1}]\label{sec:proof-main}
Assume for contradiction that $S^3$ admits two non-proportional smooth projectively equivalent Lorentzian metrics $g, \bar{g}$. Then the Benenti tensor $L$ is non-scalar and solves~\eqref{eq:sinjukov} with real spectrum everywhere by \textbf{(P1)}. By Corollary~\ref{cor:simple-nonempty}, $U_{\mathrm{sim}} \neq \emptyset$. Theorems~\ref{thm:chamber-const} and~\ref{thm:global-const} yield a real constant $c_*$ such that $\det(L_x - c_* I) = 0$ for all $x \in S^3$, directly contradicting Theorem~\ref{thm:no-global-const}. Therefore $L$ is a nonzero constant scalar multiple of $I$, and consequently $\bar{g} = c\,g$ for a nonzero real constant $c$.

For Corollary~\ref{cor:finite-pi1}, let $\pi \colon \widetilde{M} \to M$ be the universal covering of a closed connected smooth $3$-manifold $M$ with finite fundamental group. Then $\widetilde{M}$ is a closed simply connected smooth $3$-manifold, hence diffeomorphic to $S^3$ by the $3$-dimensional Poincar\'e theorem~\cite{MT07} (in fact, even without invoking Perelman's theorem, the only step of the proof of Theorem~\ref{thm:main} using the topology of $S^3$ beyond compact simple connectivity is \textbf{(P6)}, and Raymond's classification~\cite[pp.~51--53]{Ra68} already identifies any compact simply connected $3$-manifold admitting an effective smooth $S^1$-action as $S^3$). Since $\pi$ is a local diffeomorphism, $\pi^* g$ and $\pi^*\bar{g}$ are smooth projectively equivalent Lorentzian metrics on $S^3$. By Theorem~\ref{thm:main}, $\pi^*\bar{g} = c\,\pi^* g$ for a nonzero constant $c$, whence $\bar{g} = c\,g$ on $M$ by surjectivity of $\pi$ and invertibility of $d\pi$.
\end{proof}

\section{Sharpness: Noncompact Switching and Rational Homology \texorpdfstring{\mbox{$3$-Spheres}}{3-Spheres}}\label{sec:sharpness}

We now prove Propositions~\ref{prop:noncompact} and~\ref{prop:sol-sharp}, showing that neither compactness nor finiteness of $\pi_1$ can be dropped.

\begin{proof}[Proof of Proposition~\ref{prop:noncompact}]
On the central slab $M_0 := \R^3$ with coordinates $(r, T, s)$, choose a smooth strictly increasing function $\tau \colon \R \to (0, 1)$ satisfying $\tau(T) = 2e^{2T}$ for $T \le -T_0$ and $\tau(T) = 1 - 2e^{-2T}$ for $T \ge T_0$ (for a fixed $T_0 > 1$), and set
\[
g_0 := \tau\, dr^2 - \tau(1 - \tau)\, dT^2 + (1 - \tau)\, ds^2, \qquad L_0 := \operatorname{diag}(0, \tau, 1).
\]
Direct computation shows that $(g_0, L_0)$ satisfies~\eqref{eq:sinjukov} on $M_0$ (it is the Levi-Civita normal form with two constant eigenvalues $0, 1$ and one varying timelike eigenvalue $\tau(T)$).

On the open box $U_e := \{|x| < 1,\; |w| < 1,\; |y| < \delta\}$ ($\delta > 0$ small), define the flat-bump Jordan switching block $h := 2F\,dx\,dy$ and $B := \bigl(\begin{smallmatrix} a & F \\ F y^2 & a \end{smallmatrix}\bigr)$, where $b(v) := e^{-1/v^2}$ for $v < 0$ ($0$ for $v \ge 0$),
\[
F(x, y) := e^x + \tfrac{1}{2} e^{-x} b(y e^{-x}), \qquad a(x, y) := y e^x - \tfrac{1}{2} y e^{-x} b(y e^{-x}).
\]
Direct differentiation verifies $a_y = F_x$ and $a_x = y^2 F_y + y F$, so $(h, B)$ solves the $2$-dimensional Sinjukov system~\eqref{eq:indef-block} with $P(x) = 1$ and $Q(y) = y^2$. Adding a constant multiple of $I$ preserves~\eqref{eq:sinjukov}, so $(h, B + 2I)$ also solves~\eqref{eq:sinjukov} on the $(x, y)$-factor. Choose $\delta > 0$ small enough that on $U_e$ both eigenvalues $2ye^x$ and $-ye^{-x}b(ye^{-x})$ of $B$ have absolute value less than $\tfrac{1}{2}$ and both positive-$y$ overlaps below lie strictly inside $|T| > T_0$. Then on $U_e$ the spectrum of $B + 2I$ lies strictly in $(\tfrac{3}{2}, \tfrac{5}{2})$ while the $1$-dimensional pair $(dw^2, 3I)$ has eigenvalue $3$; thus both operators are everywhere invertible (defining nondegenerate projectively equivalent metric pairs by~\cite[Definition~1.1]{BM15}) with disjoint spectra. Applying the converse gluing theorem~\cite[Theorem~4]{BM11} to $(h, B + 2I)$ and $(dw^2, 3I)$ uses the gluing factors $(B + 2I) - 3I = B - I$ and $\det(3I - (B + 2I)) = \det(B - I) > 0$, producing the Lorentzian metric $g_e$ (since $\det(B - I) > 0$ preserves the $(-, +)$ signature of $h$ and makes the $dw^2$ factor positive) and compatible operator $L_e + 2I$, where
\[
g_e := h\big((B - I)\cdot, \cdot\big) \oplus \det(B - I)\, dw^2, \qquad L_e := B \oplus 1.
\]
Subtracting $2I$ recovers~\eqref{eq:sinjukov} for $(g_e, L_e)$, and linearity of~\eqref{eq:sinjukov} in the compatible $(1,1)$-tensor gives~\eqref{eq:sinjukov} for $(g_e, I - L_e)$ as well. Now glue (Figure~\ref{fig:noncompact}):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item attach a left copy $(U_-, g_e, L_e)$ to $M_0$ on $\{y > 0\} \subset U_-$ via $T = \tfrac{1}{2}(x + \log y)$, $r = \tfrac{1}{2}(x - \log y)$, $s = w$;
\item attach a right copy $(U_+, g_e, I - L_e)$ to $M_0$ on $\{y > 0\} \subset U_+$ via $-T = \tfrac{1}{2}(x + \log y)$, $s = \tfrac{1}{2}(x - \log y)$, $r = w$.
\end{itemize}
On $\{y > 0\} \subset U_e$ we have $b \equiv 0$, $F = e^x$, $a = ye^x$, and the eigenvalues of $B$ are $0$ and $2ye^x$. On the left collar $U_- \cap \{y > 0\}$, $2ye^x = 2e^{2T} = \tau(T)$, and direct substitution confirms that the collar map pulls $(g_0, L_0)$ back identically to $(g_e, L_e)$. On the right collar $U_+ \cap \{y > 0\}$, $2ye^x = 2e^{-2T} = 1 - \tau(T)$ and $h = (1 - \tau)(dT^2 - ds^2)$, so the reflected operator $I - L_e$ has varying eigenvalue $\tau(T)$ and the right collar map pulls $(g_0, L_0)$ back identically to $(g_e, I - L_e)$.

\begin{figure}[ht]
\centering
\input{figures/fig4_v098}
\caption{Construction of the simply connected noncompact switching manifold $M = U_- \cup M_0 \cup U_+$ of Proposition~\ref{prop:noncompact}, with a chart-wise schematic of the eigenvalues of $A = L + 2I$ above the three glued pieces. Across the two flat-bump Jordan seams $y = 0$ ($T \to \pm\infty$), the chamber constant-eigenvalue sets switch as $\{3\} \to \{2, 3\} \to \{2\}$, leaving empty global intersection, while the two varying block eigenvalues on each arm force any common Killing field to be parallel to both $\partial_s$ and $\partial_r$, hence zero.}
\label{fig:noncompact}
\end{figure}

The glued manifold $M$ is Hausdorff (approaching $y = 0$ inside $U_\pm$ sends $|T| \to \infty$, preventing doubled limits in $M_0$), noncompact (the sequence $(r, T, s) = (n, 0, 0)$ in $M_0$ has no limit point in $M_0$ and both arm overlaps meet $M_0$ only in $|T| > T_0$, so it escapes every compact subset of $M$), and simply connected (by van Kampen's theorem, as $M_0$, $U_\pm$, and both overlaps are simply connected). Shifting globally to the everywhere-invertible positive-spectrum tensor $A := L + 2I$ on $M$, define $\bar{g}(X, Y) := |\det A|^{-1} g(A^{-1} X, Y)$. Because $I + s(A - I)$ ($s \in [0, 1]$) remains invertible everywhere, $\bar{g}$ has Lorentzian signature $(-, +, +)$ everywhere and is projectively equivalent to $g$~\cite[Definition~1.1]{BM15}. Its three simple chambers have constant-eigenvalue sets $\{3\}$ (on $U_- \cap \{y < 0\}$), $\{2, 3\}$ (on $M_0$), and $\{2\}$ (on $U_+ \cap \{y < 0\}$), so no real constant is an eigenvalue globally. Finally, in coordinates $u := ye^x$, $v := ye^{-x}$ on each negative-$y$ arm, the two varying block eigenvalues $2u$ and $-v b(v)$ satisfy $\frac{d}{dv}(-v b(v)) = -b(v)(1 + 2/v^2) \neq 0$, hence have linearly independent differentials; this forces any common Killing field of $(g, \bar{g})$ to be a constant multiple of the spectator translation. Killing uniqueness propagates both constraints onto $M_0$, forcing the field to be parallel to both $\partial_s$ and $\partial_r$, hence zero. Thus the common isometry group is discrete.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sol-sharp}]
On $\R \times T^2$ with coordinates $(t, z)$, $z = (x, y) \in \R^2/\Z^2$, equip $T^2$ with the constant flat Lorentzian metric $h := -dx^2 + 2\,dy^2$ and set
\[
P := \begin{pmatrix} 3 & 4 \\ 2 & 3 \end{pmatrix}, \qquad B_0 := \begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix}, \qquad B_1 := P B_0 P^{-1}, \qquad v_0 := \begin{pmatrix} 1/2 \\ 0 \end{pmatrix}, \qquad v_1 := P v_0.
\]
A direct check shows $P \in \mathrm{SL}(2, \Z)$ preserves $h$ (since $3^2 - 2\cdot 2^2 = 1$) and maps the future timelike vector $(1, 0)^T$ to $(3, 2)^T$ in the same future component $\{x > 0,\; -x^2 + 2y^2 < 0\}$. Both $B_0$ and $B_1$ are integral $h$-isometries of determinant~$-1$ preserving the future cone of $h$, and both maps $z \mapsto B_i z + v_i$ are fixed-point-free involutions on $T^2$ (for $i = 0$ the $x$-coordinate shifts by $1/2 \pmod 1$; for $i = 1$ the map is conjugate to $i = 0$ by the torus automorphism $P$). Let the infinite dihedral group $\Gamma$ act on $\R \times T^2$ via the two involutions
\[
s_0(t, z) := (-t,\; B_0 z + v_0), \qquad s_1(t, z) := (2 - t,\; B_1 z + v_1).
\]
Every nontrivial translation in $\Gamma$ shifts $t$ by a nonzero even integer, and every reflection is conjugate to $s_0$ or $s_1$; hence $\Gamma$ acts freely, properly discontinuously, and cocompactly. Each generator reverses both the $t$-line orientation and the $T^2$-orientation, so the quotient $M := (\R \times T^2)/\Gamma$ is a closed orientable smooth $3$-manifold with universal cover $\R^3$ (aspherical, infinite $\pi_1$).

Its index-two translation cover $N := (\R \times T^2)/\langle s_1 s_0\rangle$ is a torus mapping torus with linear monodromy $A := B_1 B_0 = P^2 = \bigl(\begin{smallmatrix} 17 & 24 \\ 12 & 17 \end{smallmatrix}\bigr)$ (using $B_0 P^{-1} B_0 = P$ and $B_1 v_0 + v_1 = P(P + I)v_0 = (10, 7)^T \in \Z^2$), whose eigenvalues $17 \pm 12\sqrt{2}$ avoid~$1$. By the Wang sequence, $H^1(N; \R) = \R[dt]$, on which the deck involution $s_0$ acts by~$-1$; transfer gives $H^1(M; \R) = 0$, and Poincar\'e duality gives $b_1(M) = b_2(M) = 0$, so $M$ is a rational homology $3$-sphere. (Notably, the $S^3$ proof fails here because the simple spacelike eigenline $\partial_t$ reverses orientation under $s_0, s_1$, so its canonical closed $1$-form lives only on the double cover $N$ where $H^1(N; \R) \neq 0$.) Moreover, $M$ is a $\mathrm{Sol}$ torus semi-bundle and is not Seifert: its index-two subgroup $\pi_1(N) = \Z^2 \rtimes_A \Z$ has no normal infinite cyclic subgroup because $A^k \neq I$ for $k \neq 0$ and $A$ has no eigenvalue $\pm 1$, whereas every closed aspherical Seifert manifold has a normal infinite cyclic subgroup~\cite{Sco83}.

Now define $\lambda(t) := 3 + \cos(\pi t) \in [2, 4]$ and $a(t) := \lambda(t) - 1 \in [1, 3]$. Both functions are smooth and invariant under $t \mapsto -t$ and $t \mapsto 2 - t$, so the smooth Lorentzian metrics
\[
g := a(t)^2\, dt^2 + a(t)\, h, \qquad \bar{g} := \left(\frac{a(t)}{\lambda(t)}\right)^2 dt^2 + \frac{a(t)}{\lambda(t)}\, h
\]
descend to $M$; the $\Gamma$-invariant horizontal future cone of $h$ gives a global time orientation for both metrics. Writing primes for $d/dt$ and $i, j$ for torus indices, the only nonzero Christoffel symbols of $g$ are
\[
\Gamma^t_{tt} = \frac{a'}{a}, \qquad \Gamma^t_{ij} = -\frac{a'}{2a^2} h_{ij}, \qquad \Gamma^i_{tj} = \frac{a'}{2a} \delta^i_j.
\]
Setting $b := a/\lambda = 1 - 1/\lambda$, we have $b' = \lambda'/\lambda^2 = a'/\lambda^2$, whence
\[
\bar{\Gamma}^t_{tt} = \frac{b'}{b} = \frac{a'}{a\lambda} = \Gamma^t_{tt} - \frac{\lambda'}{\lambda}, \qquad \bar{\Gamma}^t_{ij} = -\frac{b'}{2b^2} h_{ij} = \Gamma^t_{ij}, \qquad \bar{\Gamma}^i_{tj} = \frac{b'}{2b}\delta^i_j = \frac{a'}{2a\lambda}\delta^i_j = \Gamma^i_{tj} - \frac{\lambda'}{2\lambda}\delta^i_j,
\]
using $\lambda - a = 1$. Thus $\bar{\Gamma}^k_{ij} - \Gamma^k_{ij} = \delta^k_i \psi_j + \delta^k_j \psi_i$ with $\psi := -\tfrac{1}{2}\,d\log\lambda \not\equiv 0$, proving that $g$ and $\bar{g}$ are projectively equivalent and non-affinely equivalent (with Benenti tensor $L = \operatorname{diag}(\lambda(t), 1, 1)$).

For geodesic completeness of either metric $\tilde{g} = \beta(t)^2 dt^2 + \beta(t) h$ (with $\beta = a$ or $\beta = a/\lambda$, uniformly bounded above and below by positive constants), lift an affinely parametrized geodesic $(t(s), z(s))$ to $\R \times \R^2$. The flat horizontal covector momentum $p := \beta(t) h(\dot{z}, \cdot) \in (\R^2)^*$ and the energy $E := \beta(t)^2 \dot{t}^2 + \beta(t)^{-1} h^{-1}(p, p)$ are both constant along the geodesic. Since $\beta$ is uniformly bounded above and away from~$0$, both $|\dot{z}(s)|$ and $|\dot{t}(s)|$ remain uniformly bounded in Euclidean norm, so every geodesic extends for all $s \in \R$.

Finally, any common Killing field $X$ of $(g, \bar{g})$ preserves $L$ and hence $\tr L = \lambda(t) + 2$, forcing its $t$-component to vanish on the dense open set $\{\lambda' \neq 0\}$ and thus everywhere on the cover $N$. The mixed Killing equation then makes its horizontal component independent of $t$, so on each flat torus fiber it is a constant translation vector $w \in \R^2$ (a periodic affine field on $\R^2$ has zero linear part). Monodromy invariance forces $A w = w$, hence $w = 0$. Therefore the common isometry group of $(M, g, \bar{g})$ is discrete.
\end{proof}

\begin{remark}[A remark on a conjecture in~\cite{BM11}]\label{rem:bm11-conj}
The index-two cover $N$ in the proof of Proposition~\ref{prop:sol-sharp} (and even the simpler constant-coefficient complete flat Lorentzian $\mathrm{Sol}$ torus bundle $(N, dt^2 + h, 2\,dt^2 + h)$) is a closed orientable non-Seifert $3$-manifold admitting two non-proportional geodesically complete Lorentzian metrics with the same geodesics. This shows that the literal Seifert conclusion of the conjecture stated at the end of Section~2 of~\cite[p.~4096]{BM11} does not hold without excluding $\mathrm{Sol}$ torus bundles. (The underlying complete flat Lorentzian $\mathrm{Sol}$ geometry is classical; see~\cite{Fr20} and~\cite[Section~8]{G} for further closed $3$-manifold examples.)
\end{remark}

\begin{remark}[Elementary product, Seifert, and Heisenberg $\mathrm{Nil}$ examples]\label{rem:other-closed}
For completeness in the landscape of Figure~\ref{fig:landscape}, several classical and elementary families of closed orientable $3$-manifolds also carry complete non-proportional Lorentzian pairs. On any product $\Sigma \times S^1$ (including $S^2 \times S^1$ and $T^3$) with a complete Riemannian surface $(\Sigma, H)$ and nonconstant periodic $f(t) > 1$ ($a := f - 1$), the warped metrics $g := -a(t)^2\,dt^2 + a(t)\,H$ and $\bar{g} := -(a/f)^2\,dt^2 + (a/f)\,H$ are complete and non-affinely projectively equivalent; similarly, any orientably fibered zero-Euler Seifert space admits a flat connection $1$-form $\alpha$ ($d\alpha = 0$, $\alpha(K) = 1$) yielding the affinely equivalent pair $\pi^* H - \alpha^2$ and $\pi^* H - 2\alpha^2$. Finally, on any cocompact left-translation quotient $\Gamma \backslash \mathrm{Heis}_3(\R)$ (a nonzero-Euler circle bundle over $T^2$ with $\mathrm{Nil}$ geometry), the left-invariant $1$-forms $\alpha := dx$, $\beta := dy$, $\gamma := dz - x\,dy$ yield the complete flat affine pair $g := 2\alpha\gamma + \beta^2$ and $\bar{g} := g + \alpha^2$ (as in~\cite[Remark~3.1]{BSV19}): the global diffeomorphism $(x, y, z) \mapsto (x, y - \tfrac{1}{2}x^2, z - \tfrac{1}{6}x^3)$ identifies $(\R^3, g)$ with Minkowski space and makes $\alpha = dx$ parallel. Full worked details and failure-mode diagnoses appear in~\cite[Section~8]{G}.
\end{remark}

\begin{figure}[ht]
\centering
\input{figures/fig5_v104}
\caption{Topological landscape of smooth Lorentzian projective equivalence on closed orientable $3$-manifolds. Finite-$\pi_1$ manifolds (green, solid) are proved rigid in Theorem~\ref{thm:main} and Corollary~\ref{cor:finite-pi1}; the $\mathrm{Sol}$ torus semi-bundle ($b_1 = 0$, Proposition~\ref{prop:sol-sharp}, illustrated by four shared geodesics with distinct null slopes) together with the selected product, zero-Euler Seifert, $\mathrm{Sol}$, and Heisenberg $\mathrm{Nil}$ examples of Remarks~\ref{rem:bm11-conj}--\ref{rem:other-closed} (red, hatched) are flexible; open classes such as closed hyperbolic $3$-manifolds, nonzero-Euler Seifert manifolds over hyperbolic orbifolds, and the remaining graph-manifold classification (gray, dashed) motivate Open Problem~\ref{prob:classification}, while higher odd spheres $S^{2k+1}$ ($k \ge 2$) are posed as an open conjecture in Conjecture~\ref{conj:odd-spheres}.}
\label{fig:landscape}
\end{figure}

\section{Discussion and Open Problems}\label{sec:discussion}

Theorem~\ref{thm:main} and Corollary~\ref{cor:finite-pi1} reveal a sharp reversal between Riemannian and Lorentzian projective geometry in dimension~$3$. Whereas Matveev's Riemannian classification~\cite{Mat02,Mat03} places $S^3$ and all lens spaces on the flexible side and rules out $\mathrm{Sol}$ and $\mathrm{Nil}$ manifolds, in smooth Lorentzian signature every closed $3$-manifold with finite fundamental group is projectively rigid, while explicit $\mathrm{Sol}$ torus bundles and the $\mathrm{Sol}$ rational homology $3$-sphere semi-bundle of Proposition~\ref{prop:sol-sharp} admit complete, time-orientable, non-affinely projectively equivalent pairs. Proposition~\ref{prop:noncompact} simultaneously demonstrates why global compactness is indispensable in our proof: without it, flat-bump Jordan collars allow chamber constant eigenvalues to switch across seams with zero global overlap and discrete common symmetry.

The topological picture for closed Lorentzian $3$-manifolds and the higher-dimensional sphere problem point naturally to the following conjecture and open problem (Figure~\ref{fig:landscape}).

\begin{conjecture}[Higher-dimensional odd spheres]\label{conj:odd-spheres}
For every integer $k \ge 2$, the odd-dimensional sphere $S^{2k+1}$ admits no two non-proportional smooth projectively equivalent Lorentzian metrics.
\end{conjecture}

Even-dimensional spheres admit no Lorentzian metrics at all because their Euler characteristic is nonzero, so odd spheres $S^{2k+1}$ are the natural higher-dimensional counterparts of Burns--Matveev Question~12.0.5. Our $3$-dimensional proof relies essentially on $2$-dimensional splitting blocks (isothermal holomorphicity in definite blocks and null coordinates~\eqref{eq:indef-block} in indefinite blocks) and on Raymond's classification of smooth $S^1$-actions on $S^3$. In higher odd dimensions $2k + 1 \ge 5$, although $g$-self-adjoint real Jordan blocks in Lorentzian signature still have size at most~$3$, additional spacelike eigendirections, simultaneous eigenvalue collisions, higher-dimensional splitting blocks, and higher-rank compact torus actions all require new arguments.

\needspace{6\baselineskip}
\begin{openproblem}[Topological classification of closed Lorentzian $3$-manifolds]\label{prob:classification}
Characterize all closed orientable smooth $3$-manifolds that admit two non-proportional smooth projectively equivalent Lorentzian metrics. In particular, does a closed orientable smooth $3$-manifold admit such a pair if and only if it is finitely covered by a surface bundle over $S^1$ whose fiber is $T^2$ (including $T^3$, $\mathrm{Nil}$, and $\mathrm{Sol}$ torus bundles) or $S^2$, or whose monodromy has finite order in the mapping class group of the fiber?
\end{openproblem}

In this direction, Theorem~\ref{thm:main} and Corollary~\ref{cor:finite-pi1} settle the spherical ($|\pi_1| < \infty$) class on the rigid side, while Proposition~\ref{prop:sol-sharp} and Remarks~\ref{rem:bm11-conj}--\ref{rem:other-closed} (with full catalogue in~\cite[Section~8]{G}) exhibit flexible examples among products $\Sigma_g \times S^1$, zero-Euler Seifert manifolds, $\mathrm{Sol}$ torus bundles and semi-bundles, and integral Heisenberg $\mathrm{Nil}$ bundles. Closed hyperbolic $3$-manifolds, nonzero-Euler Seifert manifolds over hyperbolic orbifolds (such as the Brieskorn homology sphere $\Sigma(2,3,7)$), and general graph manifolds remain natural testing grounds for a complete Lorentzian counterpart of Matveev's Riemannian classification~\cite{Mat02,Mat03}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}

%% file: figures/fig1_focused_v104.tex
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  every node/.append style={execute at begin node={\emergencystretch=0pt\hyphenpenalty=10000\exhyphenpenalty=10000\thickmuskip=5mu\medmuskip=4mu}},
  bandtitle/.style={font=\bfseries\footnotesize, anchor=west, text=black},
  colhdr/.style={font=\bfseries\small, text=black, align=center},
  greenpill/.style={
    draw=green!45!black, line width=1.15pt,
    fill=green!10, rounded corners=2.5pt,
    align=center, inner sep=3pt, text=black
  },
  greypill/.style={
    draw=black!72, dashed, line width=0.95pt,
    fill=black!19, rounded corners=2.5pt,
    align=center, inner sep=3pt, text=black
  },
  redpill/.style={
    draw=red!65!black, double, line width=0.95pt,
    fill=red!22, postaction={pattern=north east lines, pattern color=red!60!black!55},
    rounded corners=2.5pt,
    align=center, inner sep=2pt, text=black
  },
  redin/.style={
    fill=white, fill opacity=0.93, text opacity=1,
    rounded corners=1.5pt, inner sep=2pt, align=center
  },
  panelcard/.style={
    draw=black!28, line width=0.65pt, fill=black!1.0, rounded corners=4pt
  },
  bigarrow/.style={
    ->, line width=1.6pt, draw=black!80, shorten >=3pt, shorten <=3pt
  }
]

\node[greenpill, text width=4.30cm, minimum height=0.46cm] (legG) at (2.40, 17.88) {\textbf{NO} — Rigid ($\bar{g}=c\,g$ only)};
\node[greypill,  text width=3.30cm, minimum height=0.46cm] (legU) at (7.80, 17.88) {\textbf{OPEN} (unknown)};
\node[redpill,   text width=4.50cm, minimum height=0.46cm] (legR) at (13.20, 17.88) {\tikz[baseline]{\node[redin, inner sep=1.2pt]{\textbf{YES} — Non-prop.\ pair exists};}};
\draw[black!25, line width=0.6pt] (0.0, 17.44) -- (15.6, 17.44);

\node[colhdr] at (3.44, 17.16) {BEFORE (Prior Literature)};
\node[colhdr] at (12.01, 17.16) {AFTER (This Paper)};

\draw[panelcard] (0.0, 10.86) rectangle (15.6, 16.90);
\node[bandtitle] at (0.24, 16.62) {(a) Q.\ 12.0.5 \cite{BuM21}: Can non-proportional Lorentzian metrics on $S^3$ share every geodesic?};

\begin{scope}[shift={(0.24, 12.44)}]
  \draw[red!65!black, double, line width=0.90pt, fill=red!18, postaction={pattern=north east lines, pattern color=red!60!black!40}, rounded corners=2.5pt]
    (0, 0) rectangle (3.08, 3.84);
  \fill[white, rounded corners=1.5pt] (0.12, 0.12) rectangle (2.96, 3.72);
  \node[font=\scriptsize\bfseries, text=red!65!black] at (1.54, 3.48) {Riemannian: YES};
  \node[font=\scriptsize, text=black!80] at (1.54, 3.18) {Tangent $2$-plane \cite{Mat03}};
  \begin{scope}[shift={(1.54, 2.00)}]
    \draw[black!30, line width=0.5pt] (-1.00, 0) -- (1.00, 0);
    \draw[black!30, line width=0.5pt] (0, -0.82) -- (0, 0.82);
    \draw[blue!65!black, line width=1.4pt] (0,0) circle (0.70cm);
    \draw[red!70!black, dashed, line width=1.3pt] (0,0) ellipse (0.35cm and 0.70cm);
  \end{scope}
  \node[font=\scriptsize, align=center, text width=2.72cm] at (1.54, 0.58) {Circle vs.\ ellipse\\non-prop.\ pullback};
\end{scope}

\begin{scope}[shift={(3.46, 12.44)}]
  \draw[black!72, dashed, line width=0.95pt, fill=black!17, rounded corners=2.5pt]
    (0, 0) rectangle (3.18, 3.84);
  \fill[white, fill opacity=0.88, rounded corners=1.5pt] (0.11, 0.11) rectangle (3.07, 3.73);
  \node[font=\scriptsize\bfseries] at (1.59, 3.48) {Lorentzian: OPEN};
  \node[font=\scriptsize, text=black!80] at (1.59, 3.18) {Timelike $2$-plane \cite{BuM21}};
  \begin{scope}[shift={(1.59, 2.00)}]
    \draw[black!30, line width=0.5pt] (-1.00, 0) -- (1.00, 0);
    \draw[black!30, line width=0.5pt] (0, -0.80) -- (0, 0.80);
    \draw[black!65, densely dotted, line width=0.7pt] (-0.74, -0.74) -- (0.74, 0.74);
    \draw[black!65, densely dotted, line width=0.7pt] (-0.74, 0.74) -- (0.74, -0.74);
    \draw[blue!65!black, line width=1.3pt, domain=-0.60:0.60, samples=31] plot (\x, {sqrt(\x*\x + 0.25)});
    \draw[blue!65!black, line width=1.3pt, domain=-0.60:0.60, samples=31] plot (\x, {-sqrt(\x*\x + 0.25)});
    \node[fill=black!14, draw=black!70, dashed, rounded corners=2pt, inner sep=1.8pt, font=\scriptsize\bfseries] at (0, 0) {$\bar{g} \not\propto g$?};
  \end{scope}
  \node[font=\scriptsize, align=center, text width=2.84cm] at (1.59, 0.58) {Real-spectrum pairs\\remained open};
\end{scope}

\draw[black!55, dashed, line width=0.85pt, fill=black!6, rounded corners=2.5pt] (0.24, 11.04) rectangle (6.64, 12.26);
\node[align=center, text width=6.20cm, font=\scriptsize] at (3.44, 11.65)
  {\textbf{Prior partial cases (extra hypotheses):}\\[2pt]
   $C^2$-generic \cite{KM16} \;$\cdot$\; both left-inv.\ \cite{BSV19}\\
   nonreal root \cite[Cor.~1.13*]{BM15}};

\draw[bigarrow] (6.80, 13.66) -- node[above=3pt, font=\scriptsize\bfseries] {Thm.~\ref{thm:main}} (8.46, 13.66);

\begin{scope}[shift={(8.66, 12.44)}]
  \draw[red!65!black, double, line width=0.90pt, fill=red!18, postaction={pattern=north east lines, pattern color=red!60!black!40}, rounded corners=2.5pt]
    (0, 0) rectangle (2.98, 3.84);
  \fill[white, rounded corners=1.5pt] (0.12, 0.12) rectangle (2.86, 3.72);
  \node[font=\scriptsize\bfseries, text=red!65!black] at (1.49, 3.48) {Riemannian: YES};
  \node[font=\scriptsize, text=black!80] at (1.49, 3.18) {Unchanged \cite{Mat03}};
  \begin{scope}[shift={(1.49, 2.00)}]
    \draw[black!30, line width=0.5pt] (-0.98, 0) -- (0.98, 0);
    \draw[black!30, line width=0.5pt] (0, -0.82) -- (0, 0.82);
    \draw[blue!65!black, line width=1.4pt] (0,0) circle (0.68cm);
    \draw[red!70!black, dashed, line width=1.3pt] (0,0) ellipse (0.34cm and 0.68cm);
  \end{scope}
  \node[font=\scriptsize, align=center, text width=2.66cm] at (1.49, 0.58) {Still flexible\\(circle vs.\ ellipse)};
\end{scope}

\begin{scope}[shift={(11.76, 12.44)}]
  \draw[green!45!black, line width=1.25pt, fill=green!10, rounded corners=2.5pt]
    (0, 0) rectangle (3.60, 3.84);
  \fill[white, rounded corners=1.5pt] (0.12, 0.12) rectangle (3.48, 3.72);
  \node[font=\scriptsize\bfseries, text=green!35!black] at (1.80, 3.48) {NEW: Lorentzian NO};
  \node[font=\scriptsize, text=black!85] at (1.80, 3.18) {Homothetic: $g$ and $2g$};
  \begin{scope}[shift={(1.80, 2.00)}]
    \draw[black!30, line width=0.5pt] (-0.76, 0) -- (0.76, 0);
    \draw[black!30, line width=0.5pt] (0, -0.80) -- (0, 0.80);
    \draw[black!65, densely dotted, line width=0.7pt] (-0.74, -0.74) -- (0.74, 0.74);
    \draw[black!65, densely dotted, line width=0.7pt] (-0.74, 0.74) -- (0.74, -0.74);
    \draw[blue!65!black, line width=1.40pt, domain=-0.56:0.56, samples=33] plot (\x, {sqrt(\x*\x + 0.24)});
    \draw[blue!65!black, line width=1.40pt, domain=-0.56:0.56, samples=33] plot (\x, {-sqrt(\x*\x + 0.24)});
    \draw[red!70!black, dashed, line width=1.30pt, domain=-0.64:0.64, samples=33] plot (\x, {sqrt(\x*\x + 0.12)});
    \draw[red!70!black, dashed, line width=1.30pt, domain=-0.64:0.64, samples=33] plot (\x, {-sqrt(\x*\x + 0.12)});
    \draw[blue!65!black, line width=1.15pt] (-1.42, 0.00) -- (-1.14, 0.00);
    \node[font=\scriptsize, anchor=west, inner sep=1pt] at (-1.11, 0.00) {$g$};
    \draw[red!70!black, dashed, line width=1.10pt] (0.82, 0.00) -- (1.10, 0.00);
    \node[font=\scriptsize, anchor=west, inner sep=1pt] at (1.13, 0.00) {$2g$};
  \end{scope}
  \node[font=\scriptsize, align=center, text width=3.24cm] at (1.80, 0.58) {\textbf{Rigid (Thm.~\ref{thm:main}):}\\\mbox{$\bar{g} = c\,g$} globally on $S^3$};
\end{scope}

\draw[green!45!black, line width=1.20pt, fill=green!10, rounded corners=2.5pt] (8.66, 11.04) rectangle (15.36, 12.26);
\node[align=center, text width=6.44cm, font=\scriptsize] at (12.01, 11.65)
  {\textbf{NEW (Thm.~\ref{thm:main}, unconditional in $C^\infty$):}\\[2pt]
   Any smooth Lorentzian pair on $S^3$ sharing all\\
   unparametrized geodesics satisfies \mbox{$\bar{g}=c\,g$}.};

\draw[panelcard] (0.0, 5.54) rectangle (15.6, 10.64);
\node[bandtitle] at (0.24, 10.36) {(b) Closed $3$-manifolds: finite $\pi_1$ ($S^3/\Gamma$) vs.\ rational homology $3$-spheres ($b_1 = 0$)};

\begin{scope}[shift={(1.38, 9.30)}]
  \fill[black!18] (-0.64, 0.10) circle (0.46cm);
  \draw[black!78, dashed, line width=0.95pt] (-0.64, 0.10) circle (0.46cm);
  \node[font=\scriptsize\bfseries] at (-0.64, 0.10) {$S^3$};
  \draw[->, line width=0.85pt, black!80] (-0.14, 0.10) -- node[above=1pt, font=\scriptsize] {$\pi$} (0.28, 0.10);
  \fill[black!18] (0.78, 0.10) circle (0.46cm);
  \draw[black!78, dashed, line width=0.95pt] (0.78, 0.10) circle (0.46cm);
  \node[font=\scriptsize\bfseries] at (0.78, 0.10) {$S^3\!/\Gamma$};
  \node[font=\scriptsize, text=black!80] at (0.08, -0.58) {finite cover};
\end{scope}
\draw[black!72, dashed, line width=0.95pt, fill=black!19, rounded corners=2.5pt] (2.70, 8.56) rectangle (6.64, 10.00);
\node[align=center, text width=3.74cm, font=\scriptsize] at (4.67, 9.28)
  {\textbf{OPEN: Finite $\pi_1$ ($S^3/\Gamma$)}\\[3pt]
   Lens $L(p,q)$, prism,\\Poincar\'e sphere};

\draw[bigarrow] (6.80, 9.28) -- node[above=2pt, font=\scriptsize\bfseries] {Cor.~\ref{cor:finite-pi1}} (8.46, 9.28);

\begin{scope}[shift={(9.76, 9.30)}]
  \fill[green!12] (-0.64, 0.10) circle (0.46cm);
  \draw[green!45!black, line width=1.2pt] (-0.64, 0.10) circle (0.46cm);
  \node[font=\scriptsize\bfseries, text=green!35!black] at (-0.64, 0.10) {$S^3$};
  \draw[->, line width=0.85pt, green!40!black] (-0.14, 0.22) -- node[above=0.5pt, font=\scriptsize] {$\pi$} (0.28, 0.22);
  \draw[<-, line width=0.85pt, black!80] (-0.14, -0.02) -- node[below=0.5pt, font=\scriptsize] {$\pi^*$} (0.28, -0.02);
  \fill[green!12] (0.78, 0.10) circle (0.46cm);
  \draw[green!45!black, line width=1.2pt] (0.78, 0.10) circle (0.46cm);
  \node[font=\scriptsize\bfseries, text=green!35!black] at (0.78, 0.10) {$S^3\!/\Gamma$};
  \node[font=\scriptsize\bfseries, text=green!35!black] at (0.08, -0.58) {rigid ($\bar{g}=cg$)};
\end{scope}
\draw[green!45!black, line width=1.15pt, fill=green!10, rounded corners=2.5pt] (11.06, 8.56) rectangle (15.36, 10.00);
\node[align=center, text width=4.08cm, font=\scriptsize] at (13.21, 9.28)
  {\textbf{NEW: NO (all finite $\pi_1$)}\\[3pt]
   Pullback $\pi^*$ to $S^3$ forces\\
   \mbox{$\bar{g}=c\,g$} on $S^3/\Gamma$ \textbf{(Cor.~\ref{cor:finite-pi1})}};

\draw[black!72, dashed, line width=0.95pt, fill=black!19, rounded corners=2.5pt] (0.24, 5.76) rectangle (6.64, 8.30);
\node[align=center, text width=6.12cm, font=\scriptsize] at (3.44, 7.03)
  {\textbf{OPEN: Rational homology $3$-spheres}\\
   \textbf{(closed, time-orientable, $b_1 = 0$, $|\pi_1| = \infty$)}\\[5pt]
   Can two non-proportional, complete Lorentzian metrics here share the same geodesic paths?};

\draw[bigarrow] (6.80, 7.03) -- node[above=2pt, font=\scriptsize\bfseries] {Prop.~\ref{prop:sol-sharp}} (8.46, 7.03);

\begin{scope}[shift={(8.66, 5.76)}]
  \draw[red!65!black, double, line width=0.95pt, fill=red!18, postaction={pattern=north east lines, pattern color=red!60!black!42}, rounded corners=2.5pt]
    (0, 0) rectangle (6.70, 2.54);
  \fill[white, rounded corners=1.5pt] (0.13, 0.13) rectangle (6.57, 2.41);

  \begin{scope}[shift={(0.0, 0.08)}]
    \draw[black!45, line width=0.55pt] (0.66, 0.50) -- (3.16, 0.50);
    \draw[black!45, line width=0.55pt] (0.66, 0.50) -- (0.66, 2.10);
    \draw[black!22, dotted, line width=0.45pt] (1.91, 0.50) -- (1.91, 2.10);
    \draw[black!22, dotted, line width=0.45pt] (0.66, 1.28) -- (3.16, 1.28);
    \draw[blue!65!black, line width=1.15pt] plot[smooth] coordinates {
      (0.680,0.537) (0.825,0.603) (0.971,0.674) (1.116,0.752) (1.261,0.837) (1.406,0.928) (1.552,1.024) (1.697,1.125) (1.842,1.228) (1.988,1.332) (2.133,1.435) (2.279,1.536) (2.424,1.632) (2.569,1.723) (2.714,1.808) (2.859,1.886) (3.005,1.957) (3.140,2.023)
    };
    \draw[blue!65!black, line width=1.15pt] plot[smooth] coordinates {
      (0.680,2.023) (0.825,1.957) (0.971,1.886) (1.116,1.808) (1.261,1.723) (1.406,1.632) (1.552,1.536) (1.697,1.435) (1.842,1.332) (1.988,1.228) (2.133,1.125) (2.279,1.024) (2.424,0.928) (2.569,0.837) (2.714,0.752) (2.859,0.674) (3.005,0.603) (3.140,0.537)
    };
    \draw[red!70!black, dashed, line width=1.10pt] plot[smooth] coordinates {
      (0.680,0.863) (0.825,0.907) (0.971,0.953) (1.116,1.000) (1.261,1.050) (1.406,1.100) (1.552,1.150) (1.697,1.202) (1.842,1.254) (1.988,1.306) (2.133,1.358) (2.279,1.410) (2.424,1.460) (2.569,1.510) (2.714,1.560) (2.859,1.607) (3.005,1.653) (3.140,1.697)
    };
    \draw[red!70!black, dashed, line width=1.10pt] plot[smooth] coordinates {
      (0.680,1.697) (0.825,1.653) (0.971,1.607) (1.116,1.560) (1.261,1.510) (1.406,1.460) (1.552,1.410) (1.697,1.358) (1.842,1.306) (1.988,1.254) (2.133,1.202) (2.279,1.150) (2.424,1.100) (2.569,1.050) (2.714,1.000) (2.859,0.953) (3.005,0.907) (3.140,0.863)
    };
    \node[font=\scriptsize, text=black!85] at (1.91, 0.28) {base $t$};
    \node[font=\scriptsize, rotate=90, text=black!85] at (0.38, 1.30) {fiber $x$};
  \end{scope}

  \node[anchor=north west, align=left, font=\scriptsize, text width=3.18cm] at (3.30, 2.34)
    {\textbf{NEW: YES ($\mathrm{Sol}$)}\\[2pt]
     \textbf{Prop.~\ref{prop:sol-sharp}:} complete,\\
     discrete symmetry.\\[3pt]
     \textbf{Four shared paths:}};
  \draw[blue!65!black, line width=1.2pt] (3.40, 0.66) -- (3.86, 0.66);
  \node[anchor=west, font=\scriptsize] at (3.92, 0.66) {null for $g$};
  \draw[red!70!black, dashed, line width=1.15pt] (3.40, 0.34) -- (3.86, 0.34);
  \node[anchor=west, font=\scriptsize] at (3.92, 0.34) {null for $\bar{g}$};
\end{scope}

\draw[panelcard] (0.0, 0.00) rectangle (15.6, 5.34);
\node[bandtitle] at (0.24, 5.06) {(c) Compactness boundary: global root on $S^3$ vs.\ root switching on noncompact $M$};

\draw[black!72, dashed, line width=0.95pt, fill=black!19, rounded corners=2.5pt] (0.24, 3.04) rectangle (6.64, 4.76);
\node[align=center, text width=6.00cm, font=\scriptsize] at (3.44, 3.90)
  {\textbf{OPEN: Compact simply connected ($S^3$)}\\[4pt]
   Can constant roots switch across chambers on $S^3$?};

\draw[bigarrow] (6.80, 3.90) -- node[above=2pt, font=\scriptsize\bfseries] {Thm.~\ref{thm:main}} (8.46, 3.90);

\begin{scope}[shift={(8.66, 3.04)}]
  \draw[green!45!black, line width=1.2pt, fill=green!10, rounded corners=2.5pt] (0, 0) rectangle (6.70, 1.72);
  \fill[white, rounded corners=1.5pt] (0.14, 0.16) rectangle (2.14, 1.56);
  \draw[black!35, dotted, line width=0.6pt] (0.80, 0.66) -- (0.80, 1.02);
  \draw[black!35, dotted, line width=0.6pt] (1.48, 0.66) -- (1.48, 1.02);
  \draw[green!40!black, line width=2.4pt] (0.26, 0.88) -- (2.02, 0.88);
  \node[font=\scriptsize\bfseries, fill=white, inner sep=1pt] at (1.14, 1.24) {global $c_*$};
  \node[font=\scriptsize, text=green!35!black] at (1.14, 0.40) {spans $S^3 \Rightarrow\bot$};
  \node[anchor=west, align=left, font=\scriptsize, text width=4.34cm] at (2.22, 0.86)
    {\textbf{NEW: NO — Rigid}\\[4pt]
     Non-prop.\ pairs force global $c_*$,\\
     excluded by \textbf{Thms.~\ref{thm:no-global-const},~\ref{thm:global-const}}};
\end{scope}

\begin{scope}[shift={(0.24, 0.22)}]
  \draw[red!65!black, double, line width=0.85pt, fill=red!18, postaction={pattern=north east lines, pattern color=red!60!black!40}, rounded corners=2.5pt]
    (0, 0) rectangle (2.06, 2.58);
  \fill[white, rounded corners=1.5pt] (0.12, 0.12) rectangle (1.94, 2.46);
  \node[font=\scriptsize\bfseries, text=red!65!black] at (1.03, 2.18) {$B^3$: YES};
  \draw[red!70!black, line width=1.15pt] (0.30, 1.62) .. controls (0.78, 1.80) and (1.26, 1.62) .. (1.76, 1.76);
  \draw[blue!65!black, line width=1.15pt] (0.30, 1.28) .. controls (0.78, 1.42) and (1.26, 1.20) .. (1.76, 1.34);
  \draw[black!80, line width=1.10pt] (0.30, 0.92) .. controls (0.78, 0.80) and (1.26, 1.02) .. (1.76, 0.90);
  \node[font=\scriptsize, text=black!80] at (1.03, 0.42) {1 chamber \cite{BM15}};

  \draw[black!72, dashed, line width=0.95pt, fill=black!19, rounded corners=2.5pt]
    (2.18, 0) rectangle (6.40, 2.58);
  \node[align=center, font=\scriptsize, text width=3.92cm] at (4.29, 1.29)
    {\textbf{OPEN: Switching?}\\[4pt]
     Local pairs exist on $B^3$.\\
     Can a noncompact $M$\\
     switch roots across seams?};
\end{scope}

\draw[bigarrow] (6.80, 1.51) -- node[above=2pt, font=\scriptsize\bfseries] {Prop.~\ref{prop:noncompact}} (8.46, 1.51);

\begin{scope}[shift={(8.66, 0.22)}]
  \draw[red!65!black, double, line width=0.85pt, fill=red!18, postaction={pattern=north east lines, pattern color=red!60!black!40}, rounded corners=2.5pt]
    (0, 0) rectangle (2.06, 2.58);
  \fill[white, rounded corners=1.5pt] (0.12, 0.12) rectangle (1.94, 2.46);
  \node[font=\scriptsize\bfseries, text=red!65!black] at (1.03, 2.18) {$B^3$: YES};
  \draw[red!70!black, line width=1.15pt] (0.30, 1.62) .. controls (0.78, 1.80) and (1.26, 1.62) .. (1.76, 1.76);
  \draw[blue!65!black, line width=1.15pt] (0.30, 1.28) .. controls (0.78, 1.42) and (1.26, 1.20) .. (1.76, 1.34);
  \draw[black!80, line width=1.10pt] (0.30, 0.92) .. controls (0.78, 0.80) and (1.26, 1.02) .. (1.76, 0.90);
  \node[font=\scriptsize, text=black!80] at (1.03, 0.42) {unchanged \cite{BM15}};

  \draw[red!65!black, double, line width=0.95pt, fill=red!18, postaction={pattern=north east lines, pattern color=red!60!black!42}, rounded corners=2.5pt]
    (2.18, 0) rectangle (6.70, 2.58);
  \fill[white, rounded corners=1.5pt] (2.30, 0.12) rectangle (6.58, 2.46);
  \node[font=\scriptsize\bfseries] at (4.44, 2.18)
    {NEW: YES (Prop.~\ref{prop:noncompact})};
  \fill[red!7]    (2.86, 0.80) rectangle (4.04, 1.88);
  \fill[blue!5]   (4.04, 0.80) rectangle (5.28, 1.88);
  \fill[orange!8] (5.28, 0.80) rectangle (6.42, 1.88);
  \draw[black!22, line width=0.55pt] (2.86, 1.10) -- (6.42, 1.10);
  \draw[black!22, line width=0.55pt] (2.86, 1.60) -- (6.42, 1.60);
  \draw[black!75, densely dotted, line width=1.05pt] (4.04, 0.76) -- (4.04, 1.92);
  \draw[black!75, densely dotted, line width=1.05pt] (5.28, 0.76) -- (5.28, 1.92);
  \draw[red!70!black, line width=3.0pt] (2.88, 1.60) -- (5.28, 1.60);
  \draw[blue!65!black, line width=3.0pt] (4.04, 1.10) -- (6.40, 1.10);
  \node[font=\scriptsize\bfseries, anchor=east] at (2.82, 1.60) {$3$};
  \node[font=\scriptsize\bfseries, anchor=east] at (2.82, 1.10) {$2$};
  \node[font=\scriptsize\bfseries] at (3.45, 0.58) {$U_-$};
  \node[font=\scriptsize\bfseries] at (4.66, 0.58) {$M_0$};
  \node[font=\scriptsize\bfseries] at (5.85, 0.58) {$U_+$};
  \node[font=\scriptsize, text=black!80] at (4.44, 0.30) {Roots $\{3\}\!\to\!\{2,3\}\!\to\!\{2\}$};
\end{scope}

\end{tikzpicture}

%% file: figures/fig2_v101.tex
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  every node/.append style={execute at begin node={\emergencystretch=0pt\hyphenpenalty=10000\exhyphenpenalty=10000\thickmuskip=5mu\medmuskip=4mu}},
  track1/.style={
    draw=blue!60!black, line width=1.0pt, fill=blue!6,
    rounded corners=3pt, align=center, inner sep=5.5pt, text width=6.70cm
  },
  track2/.style={
    draw=black!75, double, line width=0.85pt, fill=black!5,
    rounded corners=3pt, align=center, inner sep=5.5pt, text width=6.70cm
  },
  trackhdr/.style={font=\bfseries\scriptsize, text=black!80},
  basebox/.style={
    draw=black!75, dashed, line width=0.95pt, fill=black!4,
    rounded corners=3pt, align=center, inner sep=6pt, text width=14.6cm
  },
  contrabox/.style={
    draw=green!45!black, line width=1.5pt, fill=green!10,
    rounded corners=4pt, align=center, inner sep=6pt, text width=14.6cm
  },
  arr/.style={->, line width=1.15pt, draw=black!80, shorten >=2pt, shorten <=2pt}
]

\node[font=\bfseries\footnotesize, text=black!85] (pipehdr) at (0, 1.02)
  {Proof-by-contradiction pipeline for Theorem~\ref{thm:main} (colors track proof branches, not Fig.~\ref{fig:tldr} status)};

\node[basebox] (start) at (0, 0)
  {\textbf{Assumption for contradiction:} Non-proportional pair $(g, \bar{g})$ on $S^3$ (non-scalar Benenti $L$ solving~\eqref{eq:sinjukov}).\\
   By \textbf{(P1)} \cite{BM15}, all eigenvalues are real everywhere: $\lambda_1(x) \le \lambda_2(x) \le \lambda_3(x)$. By Lemma~\ref{lem:no-affine}, $\nabla L \not\equiv 0$.};

\node[trackhdr] (hdr1) at (-3.90, -1.42) {Track I: Existence of a global constant root $c_*$};
\node[trackhdr] (hdr2) at (3.90, -1.42) {Track II: Exclusion of every global constant root};

\node[track1, anchor=north] (L1) at (-3.90, -1.78)
  {\textbf{1. Measure-Zero Multiple Values (Theorem~\ref{thm:measure-zero})}\\[2pt]
   Indefinite $2$-blocks: ${W(s) = 2 - 2ks}$ on compact fibers.\\
   $J_3$ triples: transport surface $\Sigma_c$ and ${E(b) = 4k \neq 0}$.\\
   $\Longrightarrow\;\meas(C_{\mathrm{mult}})=0$, so $U_{\mathrm{sim}}\neq\emptyset$ (Corollary~\ref{cor:simple-nonempty}).};

\node[track1, below=0.56cm of L1] (L2)
  {\textbf{2. Chamber Recurrence (Theorem~\ref{thm:chamber-const})}\\[2pt]
   Normalized timelike flow $\Phi_s$ is complete on each chamber $C\subset U_{\mathrm{sim}}$.\\
   Recurrence on finite-mass gap-separated sets $D_\delta$ forces\\
   at least one constant root on $C$: $|\mathcal{E}(C)|\in\{1,2\}$.};

\node[track1, below=0.56cm of L2] (L3)
  {\textbf{3. Global Propagation (Theorem~\ref{thm:global-const})}\\[2pt]
   Finite volume blocks spectator mixed collisions (Lemma~\ref{lem:no-spectator-mixed}).\\
   Continuous selector\\
   $E\colon S^3\to C_{\mathrm{mult}}\cup\{\text{chamber consts}\}$\\
   has measure-zero image $\stackrel{\text{IVT}}{\Longrightarrow}\;\exists\, c_*\in\R$ global root.};

\node[track2, anchor=north] (R1) at (3.90, -1.78)
  {\textbf{A. No Isometric $T^2$-Action for Non-Scalar $L$ (Lemma~\ref{lem:no-T2})}\\[2pt]
   \textbf{(P4)} fixes $L$ under $T^2$; \textbf{(P6)} gives two singular circles.\\
   At an intermediate torus, global norms ${G_i = k_i(a - c_i)}$ force\\
   two \emph{orthogonal} generators to both be timelike (${G_1, G_2 < 0}$),\\
   impossible in signature $(-,+,+)$.};

\node[track2, below=0.56cm of R1] (R2)
  {\textbf{B. No Isometric $S^1$-Action for Non-Scalar $L$ (Theorem~\ref{thm:no-S1})}\\[2pt]
   Levi-Civita separation splits by $0,1,2,$ or $3$ nonzero components of $K$.\\
   $2$ nonzero $\Rightarrow$ quartic division $\Rightarrow$ $T^2$-action (Lemma~\ref{lem:no-T2}).\\
   $1$ nonzero $\Rightarrow$ locally free: closed form upstairs on $S^3$;\\
   fixed circle: shortest $q$-geodesic sign contradiction on $D^2$.};

\node[track2, below=0.56cm of R2] (R3)
  {\textbf{C. No Global Constant Root (Theorem~\ref{thm:no-global-const})}\\[2pt]
   Rank-$\le 1$ shift impossible (Lemma~\ref{lem:no-rank1}).\\
   Signed-square Killing prolongation of $Q_{c_*}$ yields global Killing\\
   field $\alpha^\sharp\neq 0 \;\stackrel{\mathbf{(P5)}}{\Longrightarrow}\;$ compact torus with $S^1\subset\Isom(S^3,g)$ (contradicts~B).};

\node[contrabox, anchor=north] (bot) at ($(start.south |- R3.south) + (0, -0.64cm)$)
  {\textbf{CONTRADICTION (Section~\ref{sec:propagation}):} Theorem~\ref{thm:global-const} supplies a global constant eigenvalue $c_*$,\\
   contradicting Theorem~\ref{thm:no-global-const}. Hence $L$ is a constant multiple of $I$, so $\bar{g}$ is a constant multiple of $g$.};

\draw[arr] (start.south -| L1.north) -- (hdr1.north);
\draw[arr] (start.south -| R1.north) -- (hdr2.north);
\draw[arr] (L1.south) -- (L2.north);
\draw[arr] (L2.south) -- (L3.north);
\draw[arr] (R1.south) -- (R2.north);
\draw[arr] (R2.south) -- (R3.north);
\draw[arr] (L3.south) -- (L3.south |- bot.north);
\draw[arr] (R3.south) -- (R3.south |- bot.north);

\end{tikzpicture}

%% file: figures/fig3_v104.tex
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  every node/.append style={execute at begin node={\emergencystretch=0pt\hyphenpenalty=10000\exhyphenpenalty=10000\thickmuskip=5mu\medmuskip=4mu}},
  panelbox/.style={draw=black!28, line width=0.65pt, fill=black!1.2, rounded corners=4pt}
]

\draw[panelbox] (0.0, -3.55) rectangle (7.6, 3.35);
\node[font=\bfseries\scriptsize, anchor=west] at (0.24, 3.00) {(a) Case 1: Locally free $S^1$-action (schematic)};

\begin{scope}
  \clip[rounded corners=6pt] (0.30, -1.76) rectangle (7.30, 2.58);
  \fill[blue!4] (0.30, -1.76) rectangle (7.30, 2.58);

  \draw[blue!48!black, line width=0.55pt, ->] (0.44, 1.72) .. controls (2.20, 1.88) and (5.00, 1.58) .. (7.16, 1.72);
  \draw[blue!48!black, line width=0.55pt, ->] (0.44, 1.40) .. controls (2.20, 1.54) and (5.00, 1.28) .. (7.16, 1.40);
  \draw[blue!48!black, line width=0.55pt, ->] (0.44, -1.56) .. controls (2.20, -1.46) and (5.00, -1.64) .. (7.16, -1.56);

  \fill[black!10]
    (0.56, -0.04) .. controls (0.56, 1.24) and (2.10, 1.36) .. (3.24, 1.28)
                  .. controls (4.50, 1.20) and (5.20, 0.88) .. (5.16, -0.06)
                  .. controls (5.12, -0.92) and (4.26, -1.08) .. (3.00, -1.02)
                  .. controls (1.76, -0.96) and (0.56, -0.94) .. (0.56, -0.04) -- cycle;
  \draw[black!78, dashed, line width=1.0pt]
    (0.56, -0.04) .. controls (0.56, 1.24) and (2.10, 1.36) .. (3.24, 1.28)
                  .. controls (4.50, 1.20) and (5.20, 0.88) .. (5.16, -0.06)
                  .. controls (5.12, -0.92) and (4.26, -1.08) .. (3.00, -1.02)
                  .. controls (1.76, -0.96) and (0.56, -0.94) .. (0.56, -0.04) -- cycle;

  \fill[violet!16]
    (1.22, -0.04) .. controls (1.20, 0.58) and (2.00, 0.74) .. (2.82, 0.60)
                  .. controls (3.34, 0.52) and (3.92, 0.74) .. (4.42, 0.44)
                  .. controls (4.70, 0.26) and (4.66, -0.46) .. (4.18, -0.60)
                  .. controls (3.52, -0.76) and (3.00, -0.50) .. (2.34, -0.62)
                  .. controls (1.60, -0.74) and (1.24, -0.44) .. (1.22, -0.04) -- cycle;
  \draw[violet!65!black, line width=1.25pt]
    (1.22, -0.04) .. controls (1.20, 0.58) and (2.00, 0.74) .. (2.82, 0.60)
                  .. controls (3.34, 0.52) and (3.92, 0.74) .. (4.42, 0.44)
                  .. controls (4.70, 0.26) and (4.66, -0.46) .. (4.18, -0.60)
                  .. controls (3.52, -0.76) and (3.00, -0.50) .. (2.34, -0.62)
                  .. controls (1.60, -0.74) and (1.24, -0.44) .. (1.22, -0.04) -- cycle;

  \foreach \xx/\yy in {0.90/0.36, 0.94/-0.42, 2.86/-0.79, 4.86/0.36, 4.80/-0.44} {
    \draw[black!85, line width=0.75pt, {Stealth[length=3.0pt,width=2.1pt]}-{Stealth[length=3.0pt,width=2.1pt]}]
      (\xx-0.09, \yy-0.13) -- (\xx+0.09, \yy+0.13);
  }
\end{scope}

\draw[blue!60!black, line width=1.0pt, rounded corners=6pt] (0.30, -1.76) rectangle (7.30, 2.58);

\begin{scope}[shift={(5.30, -0.96)}]
  \fill[white, fill opacity=0.96, rounded corners=2pt] (0, 0) rectangle (1.88, 1.82);
  \draw[black!55, line width=0.6pt, rounded corners=2pt] (0, 0) rectangle (1.88, 1.82);
  \node[font=\scriptsize\bfseries] at (0.94, 1.60) {cutoff $\chi(\lambda)$};
  \draw[black!60, line width=0.5pt, ->] (0.40, 0.42) -- (1.76, 0.42);
  \draw[black!60, line width=0.5pt, ->] (0.40, 0.42) -- (0.40, 1.40);
  \draw[black!35, dotted, line width=0.45pt] (0.40, 1.12) -- (1.64, 1.12);
  \draw[black!45, dotted, line width=0.45pt] (1.04, 0.42) -- (1.04, 1.16);
  \node[font=\scriptsize, anchor=east] at (0.37, 1.12) {$1$};
  \node[font=\scriptsize, anchor=east] at (0.37, 0.42) {$0$};
  \node[font=\scriptsize] at (1.04, 0.20) {$c$};
  \node[font=\scriptsize] at (1.64, 0.20) {$\lambda$};
  \draw[violet!65!black, line width=1.10pt]
    (0.46, 0.42) -- (0.58, 0.42) .. controls (0.72, 0.42) and (0.78, 1.12) .. (0.92, 1.12)
    -- (1.16, 1.12) .. controls (1.30, 1.12) and (1.36, 0.42) .. (1.50, 0.42) -- (1.62, 0.42);
\end{scope}

\node[fill=white, fill opacity=0.95, text opacity=1, rounded corners=1.5pt, inner sep=2.2pt, font=\scriptsize\bfseries, anchor=north west]
  at (0.44, 2.48) {Ambient $S^3$: $\eta_0 = K^\flat / g(K,K)$ on $S^3 \setminus H$};
\node[fill=white, fill opacity=0.95, text opacity=1, rounded corners=1.5pt, inner sep=1.4pt, font=\scriptsize\bfseries, text=blue!55!black]
  at (6.26, 1.94) {$S^1$ orbits $K$};
\node[fill=white, fill opacity=0.94, text opacity=1, rounded corners=1.5pt, inner sep=1.6pt, font=\scriptsize\bfseries]
  at (2.88, 0.96) {Splitting nbhd $W \supset H$};
\node[fill=white, fill opacity=0.92, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt, align=center, font=\scriptsize]
  at (2.92, -0.04) {\textbf{Zero set $H = \{\lambda = c\}$}\\$\ker\eta_1 = N \oplus F$};
\node[fill=white, fill opacity=0.96, text opacity=1, rounded corners=1.5pt, inner sep=1.6pt, font=\scriptsize\bfseries]
  at (2.06, -1.24) {$N$ transverse to $K$};
\draw[black!80, line width=0.6pt, ->] (1.28, -1.10) -- (1.02, -0.60);

\node[draw=black!55, fill=white, rounded corners=2pt, align=center, inner sep=4.5pt, text width=6.9cm] at (3.80, -2.72)
  {Global patched $1$-form $\eta = \chi(\lambda)\eta_1 + (1-\chi(\lambda))\eta_0$:\\
   $d\lambda\wedge(\eta_1-\eta_0)=0 \;\Rightarrow\; d\eta = 0$, $\eta(K)=1 \;\Rightarrow\;$ contradicts $H^1(S^3)=0$.};

\draw[panelbox] (8.0, -3.55) rectangle (15.6, 3.35);
\node[font=\bfseries\scriptsize, anchor=west] at (8.24, 3.00) {(b) Case 2: Fixed-circle $S^1$-action (disk $D^2$)};

\fill[blue!5] (11.42, 0.24) circle (1.84cm);
\draw[black!85, line width=1.6pt] (11.42, 0.24) circle (1.84cm);

\node[black, align=center] at (11.65, 2.44)
  {\textbf{$\partial D^2$ (fixed circle):} axial eigenvalue $d < c$};

\fill[green!40!black] (10.56, -0.10) circle (3.0pt);
\node[black, align=center, inner sep=1pt] at (11.42, -0.82)
  {\textbf{$p_0 \in \operatorname{int} D^2$ ($\bullet$)}\\$K$ timelike\\$\bar{L}-cI > 0$};

\node[fill=red!65!black, minimum size=5.5pt, inner sep=0pt] (q1) at (13.01, 1.16) {};
\node[black, anchor=west, align=left] at (13.18, 1.24)
  {\textbf{$q_1 \in \partial D^2$ ($\blacksquare$)}\\$I_c \le 0$};

\draw[black, line width=1.35pt, ->, shorten >=3.5pt, shorten <=3.5pt]
  (10.56, -0.10) .. controls (11.35, 0.36) and (12.12, 0.74) .. (q1.center)
  node[pos=0.44, above=3pt, sloped, black, inner sep=1pt] {shortest $q$-geodesic $\gamma$};

\node[draw=black!55, fill=white, rounded corners=2pt, align=center, inner sep=4.5pt, text width=7.0cm] at (11.80, -2.72)
  {Conserved $I_c(\dot\gamma) = q(\adj(\bar{L}-cI)\dot\gamma,\dot\gamma)$:\\
   \textbf{$I_c > 0$ at $p_0$ ($\bullet$)} \; vs.\\
   \textbf{$I_c \le 0$ at $q_1 \in \partial D^2$ ($\blacksquare$)} $\;\Rightarrow\;$ contradiction.};

\end{tikzpicture}

%% file: figures/fig4_v098.tex
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  every node/.append style={execute at begin node={\emergencystretch=0pt\hyphenpenalty=10000\exhyphenpenalty=10000\thickmuskip=5mu\medmuskip=4mu}}
]

\fill[red!8]    (0.50, 4.34) rectangle (4.05, 7.56);
\fill[black!7]  (4.05, 4.34) rectangle (4.65, 7.56);
\fill[blue!6]   (4.65, 4.34) rectangle (11.15, 7.56);
\fill[black!7]  (11.15, 4.34) rectangle (11.75, 7.56);
\fill[orange!9] (11.75, 4.34) rectangle (15.30, 7.56);

\draw[black!25, dotted, line width=0.6pt] (0.50, 5.20) -- (15.30, 5.20);
\draw[black!25, dotted, line width=0.6pt] (0.50, 6.70) -- (15.30, 6.70);

\draw[black!60, dashed, line width=0.75pt] (4.65, 4.34) -- (4.65, 7.56);
\draw[black!60, dashed, line width=0.75pt] (11.15, 4.34) -- (11.15, 7.56);

\draw[black!70, line width=0.8pt] (0.50, 4.34) -- (15.30, 4.34);
\draw[black!70, line width=0.8pt] (0.50, 7.56) -- (15.30, 7.56);
\draw[black!65, dashed, line width=0.75pt] (0.50, 4.34) -- (0.50, 7.56);
\draw[black!65, dashed, line width=0.75pt] (15.30, 4.34) -- (15.30, 7.56);

\foreach \yy/\lbl in {5.20/2, 6.70/3} {
  \draw[black!80, line width=0.75pt] (0.40, \yy) -- (0.50, \yy);
  \node[anchor=east, font=\scriptsize\bfseries] at (0.36, \yy) {$\lbl$};
}
\node[rotate=90, font=\scriptsize\bfseries, text=black!85] at (-0.12, 5.95) {Eigenvalues of $A$};

\node[above=2pt, font=\scriptsize\bfseries, align=center] at (4.05, 7.64)
  {Left Jordan seam\\$y = 0$ ($T \to -\infty$)};
\node[above=2pt, font=\scriptsize\bfseries, align=center] at (11.75, 7.64)
  {Right Jordan seam\\$y = 0$ ($T \to +\infty$)};

\draw[black, line width=1.65pt] (0.56, 6.70) -- (11.75, 6.70);
\draw[red!70!black, line width=1.35pt] (11.75, 6.70) .. controls (12.85, 6.80) and (14.10, 7.08) .. (15.22, 7.36);

\draw[red!70!black, line width=1.35pt] (0.56, 4.54) .. controls (1.70, 4.86) and (2.95, 5.10) .. (4.05, 5.20);
\draw[black, line width=1.65pt] (4.05, 5.20) -- (15.22, 5.20);

\draw[blue!65!black, line width=1.40pt] (0.56, 5.96) .. controls (1.95, 5.40) and (3.15, 5.20) .. (4.05, 5.20);
\draw[blue!65!black, line width=1.45pt]
  (4.05, 5.20) .. controls (5.80, 5.20) and (6.80, 5.34) .. (7.90, 5.95)
               .. controls (9.00, 6.56) and (10.00, 6.70) .. (11.75, 6.70);
\draw[blue!65!black, line width=1.40pt] (11.75, 6.70) .. controls (12.65, 6.70) and (13.85, 6.50) .. (15.22, 5.92);

\fill[black] (4.05, 5.20) circle (2.6pt);
\fill[black] (11.75, 6.70) circle (2.6pt);

\node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (2.25, 7.06) {constant root $3$};
\node[font=\scriptsize, text=blue!55!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (2.52, 6.04) {$2 - v\,b(v)$};
\node[font=\scriptsize, text=red!65!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (2.15, 4.64) {$2 + 2u$};

\node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt] at (7.90, 7.06) {constant root $3$};
\node[font=\scriptsize\bfseries, text=blue!55!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt] at (7.02, 6.18) {$2 + \tau(T)$};
\node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt] at (7.90, 4.84) {constant root $2$};

\node[font=\scriptsize, text=red!65!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (13.65, 7.26) {$3 - 2u$};
\node[font=\scriptsize, text=blue!55!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (13.38, 5.76) {$3 + v\,b(v)$};
\node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt] at (13.55, 4.84) {constant root $2$};

\node[font=\scriptsize, text=black!80] at (7.90, 4.06)
  {\emph{Chart-wise schematic} (fixed $x$ in $U_\pm$, coordinate $T$ in $M_0$; seams at $y=0$, $T\to\pm\infty$)};

\fill[red!20] (0.50, 0.00) rectangle (4.05, 3.76);
\fill[pattern=north east lines, pattern color=red!60!black!50] (0.50, 0.00) rectangle (4.05, 3.76);
\draw[red!65!black, double, line width=0.95pt] (0.50, 3.76) -- (4.05, 3.76) -- (4.05, 0.00) -- (0.50, 0.00);
\draw[red!65!black, dashed, line width=1.05pt] (0.50, 0.00) -- (0.50, 3.76);
\node[fill=white, fill opacity=0.94, text opacity=1, rounded corners=2pt, align=center, inner sep=3.5pt, text width=3.18cm] at (2.275, 1.88)
  {\textbf{Left arm $U_-$ ($y < 0$)}\\[3pt]
   $A = (B + 2I) \oplus 3$\\
   constant root: $\mathbf{\{3\}}$\\[4pt]
   flat bump $b > 0$\\
   $2$ varying roots\\
   $\Rightarrow K \parallel \partial_s$};

\draw[black!75, dashed, line width=0.85pt, fill=black!14] (4.05, 0.00) rectangle (4.65, 3.76);
\node[rotate=90, font=\scriptsize\bfseries] at (4.35, 1.88) {overlap $y>0$};
\draw[black!75, dashed, line width=0.85pt, fill=black!14] (11.15, 0.00) rectangle (11.75, 3.76);
\node[rotate=90, font=\scriptsize\bfseries] at (11.45, 1.88) {overlap $y>0$};

\draw[blue!60!black, line width=1.1pt, fill=blue!6, rounded corners=3.5pt]
  (4.65, 0.00) rectangle (11.15, 3.76);
\node[align=center, text width=6.18cm] at (7.90, 2.84)
  {\textbf{Central slab $M_0 = \R^3_{(r,T,s)}$} \; (constant roots: $\mathbf{\{2, 3\}}$)\\[3pt]
   $g_0 = \tau\,dr^2 - \tau(1-\tau)\,dT^2 + (1-\tau)\,ds^2$\\
   $A_0 = \operatorname{diag}(2,\; 2+\tau(T),\; 3)$};
\node[draw=blue!50!black, fill=white, rounded corners=2pt, align=center, inner sep=4.5pt, text width=6.04cm, font=\scriptsize] at (7.90, 0.98)
  {\textbf{Exponential ends:} \mbox{$\tau(T)=2e^{2T}$ ($T\le -T_0$)},\\
   \mbox{$\tau(T)=1-2e^{-2T}$ ($T\ge T_0$)}; glued on $y>0$};

\fill[orange!20] (11.75, 0.00) rectangle (15.30, 3.76);
\fill[pattern=north west lines, pattern color=orange!65!black!55] (11.75, 0.00) rectangle (15.30, 3.76);
\draw[orange!70!black, double, line width=0.95pt] (15.30, 3.76) -- (11.75, 3.76) -- (11.75, 0.00) -- (15.30, 0.00);
\draw[orange!70!black, dashed, line width=1.05pt] (15.30, 0.00) -- (15.30, 3.76);
\node[fill=white, fill opacity=0.94, text opacity=1, rounded corners=2pt, align=center, inner sep=3.5pt, text width=3.18cm] at (13.525, 1.88)
  {\textbf{Right arm $U_+$ ($y < 0$)}\\[3pt]
   $A = (3I - B) \oplus 2$\\
   constant root: $\mathbf{\{2\}}$\\[4pt]
   flat bump $b > 0$\\
   $2$ varying roots\\
   $\Rightarrow K \parallel \partial_r$};

\draw[black, line width=1.8pt] (4.05, 4.34) -- (4.05, 7.64);
\draw[black, line width=1.8pt] (11.75, 4.34) -- (11.75, 7.64);
\draw[black, line width=1.8pt] (4.05, -0.08) -- (4.05, 3.76);
\draw[black, line width=1.8pt] (11.75, -0.08) -- (11.75, 3.76);

\node[draw=black!55, fill=black!3, rounded corners=3pt, align=center, inner sep=4.5pt, text width=15.05cm] at (7.90, -0.90)
  {\textbf{Chamber constants of $A = L + 2I$:} \; $\mathbf{\{3\}}$ on $U_-$ $\to$ $\mathbf{\{2, 3\}}$ on $M_0$ $\to$ $\mathbf{\{2\}}$ on $U_+$ (empty global intersection).\\
   \textbf{Discrete symmetry:} independent arms force any common Killing field parallel to $\partial_s$ and $\partial_r$, so $K \equiv 0$.};

\end{tikzpicture}

%% file: figures/fig5_v104.tex
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  every node/.append style={execute at begin node={\emergencystretch=0pt\hyphenpenalty=10000\exhyphenpenalty=10000\thickmuskip=5mu\medmuskip=4mu}}
]

\node[font=\bfseries\scriptsize] at (2.26, 8.20) {PROVED RIGID (This Paper)};
\node[font=\bfseries\scriptsize] at (7.99, 8.20) {CONSTRUCTED FLEXIBLE PAIRS};
\node[font=\bfseries\scriptsize] at (13.56, 8.20) {OPEN CLASSES (Section~\ref{sec:discussion})};

\draw[green!45!black, line width=1.2pt, fill=green!9, rounded corners=3.5pt] (0.00, 0.00) rectangle (4.52, 7.90);

\begin{scope}[shift={(2.26, 6.56)}]
  \fill[white, fill opacity=0.88, rounded corners=3pt] (-2.04, -0.94) rectangle (2.04, 0.94);
  \fill[green!12] (-1.12, 0.18) circle (0.50cm);
  \draw[green!45!black, line width=1.2pt] (-1.12, 0.18) circle (0.50cm);
  \node[font=\scriptsize\bfseries, text=green!35!black] at (-1.12, 0.18) {$S^3$};
  \draw[->, line width=0.9pt, green!40!black] (-0.54, 0.28) -- node[above=0.5pt, font=\scriptsize] {$\pi$} (0.52, 0.28);
  \draw[<-, line width=0.9pt, black!80] (-0.54, 0.02) -- node[below=0.5pt, font=\scriptsize] {$\pi^*$} (0.52, 0.02);
  \fill[green!12] (1.12, 0.18) circle (0.50cm);
  \draw[green!45!black, line width=1.2pt] (1.12, 0.18) circle (0.50cm);
  \node[font=\scriptsize\bfseries, text=green!35!black] at (1.12, 0.18) {$S^3\!/\Gamma$};
  \node[font=\scriptsize\bfseries, text=green!35!black] at (0, -0.68) {Proportionality descends};
\end{scope}

\node[align=center, text width=4.12cm] at (2.26, 3.48)
  {\textbf{Finite $\pi_1$ (spherical space forms)}\\[4pt]
   \begin{tabular}{@{}l@{}}
   $\bullet\; S^3$ (Theorem~\ref{thm:main})\\
   $\bullet\;$ Lens spaces $L(p,q)$\\
   $\bullet\;$ Prism manifolds\\
   $\bullet\;$ Poincar\'e homology sphere
   \end{tabular}\\[5pt]
   \textbf{Corollary~\ref{cor:finite-pi1}:}\\
   $\bar{g}=c\,g$ unconditionally in $C^\infty$.};

\begin{scope}[shift={(0.20, 0.22)}]
  \draw[black!45, dotted, line width=0.7pt, fill=white, rounded corners=2pt] (0,0) rectangle (4.12, 1.18);
  \node[align=center, font=\scriptsize, text width=3.92cm] at (2.06, 0.59)
    {\textbf{On $S^3$ \& $L(p,q)$:}\\[2pt]
     \textbf{\color{red!65!black}Riem: YES} \cite{Mat02,Mat03}\\
     vs.\ \textbf{\color{green!35!black}Lor: NO} (Cor.~\ref{cor:finite-pi1})};
\end{scope}

\draw[red!65!black, double, line width=0.95pt, fill=red!20, postaction={pattern=north east lines, pattern color=red!60!black!48}, rounded corners=3.5pt]
  (5.62, 4.10) rectangle (10.36, 7.90);
\fill[white, rounded corners=2pt] (5.78, 4.26) rectangle (10.20, 7.74);

\node[font=\scriptsize\bfseries, text=black!90] at (7.99, 7.56) {4 shared geodesics ($g$ vs.\ $\bar{g}$)};
\begin{scope}[shift={(6.64, 6.38)}, scale=0.70]
  \draw[black!45, line width=0.55pt] (0.0, 0.0) rectangle (3.74, 1.44);
  \draw[black!22, dotted, line width=0.45pt] (1.87, 0.0) -- (1.87, 1.44);
  \draw[black!22, dotted, line width=0.45pt] (0.0, 0.72) -- (3.74, 0.72);
  \draw[blue!65!black, line width=1.05pt] plot[smooth] coordinates {
    (0.30,0.12) (0.76,0.28) (1.22,0.46) (1.68,0.64) (2.06,0.80) (2.52,0.98) (2.98,1.16) (3.44,1.32)
  };
  \draw[blue!65!black, line width=1.05pt] plot[smooth] coordinates {
    (0.30,1.32) (0.76,1.16) (1.22,0.98) (1.68,0.80) (2.06,0.64) (2.52,0.46) (2.98,0.28) (3.44,0.12)
  };
  \draw[red!70!black, dash pattern=on 3.2pt off 2.2pt, dash phase=1.4pt, line width=1.00pt] (1.87,0.72) -- (0.30,0.39);
  \draw[red!70!black, dash pattern=on 3.2pt off 2.2pt, dash phase=1.4pt, line width=1.00pt] (1.87,0.72) -- (3.44,1.05);
  \draw[red!70!black, dash pattern=on 3.2pt off 2.2pt, dash phase=1.4pt, line width=1.00pt] (1.87,0.72) -- (0.30,1.05);
  \draw[red!70!black, dash pattern=on 3.2pt off 2.2pt, dash phase=1.4pt, line width=1.00pt] (1.87,0.72) -- (3.44,0.39);
\end{scope}

\node[align=center, text width=4.26cm, font=\scriptsize] at (7.99, 5.26)
  {\textbf{New: Rational homology $3$-sphere}\\[2pt]
   ($|\pi_1|=\infty$, $b_1=0$, Prop.~\ref{prop:sol-sharp}):\\
   complete $\mathrm{Sol}$, discrete sym.\\[3pt]
   \mbox{\textbf{\color{green!35!black}Riem: NO} \cite{Mat03} $\leftrightarrow$ \textbf{\color{red!65!black}Lor: YES}}};

\draw[red!65!black, double, line width=0.95pt, fill=red!20, postaction={pattern=north east lines, pattern color=red!60!black!48}, rounded corners=3.5pt]
  (5.62, 0.00) rectangle (10.36, 3.80);
\fill[white, rounded corners=2pt] (5.78, 0.16) rectangle (10.20, 3.64);

\begin{scope}[shift={(6.86, 3.16)}, scale=0.68]
  \fill[red!14] (0,0) ellipse (0.76 and 0.40);
  \draw[red!65!black, line width=1.0pt] (0,0) ellipse (0.76 and 0.40);
  \fill[white] (-0.26, -0.02) .. controls (-0.10, 0.11) and (0.10, 0.11) .. (0.26, -0.02)
               .. controls (0.12, -0.12) and (-0.12, -0.12) .. (-0.26, -0.02) -- cycle;
  \draw[red!65!black, line width=0.85pt] (-0.34, 0.03) .. controls (-0.16, -0.15) and (0.16, -0.15) .. (0.34, 0.03);
  \draw[red!65!black, line width=0.85pt] (-0.26, -0.02) .. controls (-0.10, 0.11) and (0.10, 0.11) .. (0.26, -0.02);
\end{scope}
\node[font=\scriptsize\bfseries] at (6.86, 2.66) {$T^3,\; \Sigma_g\!\times\!S^1$};

\begin{scope}[shift={(9.14, 3.16)}, scale=0.68]
  \draw[red!65!black, line width=0.95pt] (-0.56, -0.32) rectangle (0.56, 0.32);
  \foreach \xx in {-0.30, 0.0, 0.30} {
    \draw[red!65!black, line width=0.7pt, ->] (\xx, -0.26) -- (\xx, 0.26);
  }
\end{scope}
\node[font=\scriptsize\bfseries] at (9.14, 2.66) {Seifert ($e\!=\!0$)};

\node[align=center, text width=4.18cm, font=\scriptsize] at (7.99, 1.30)
  {\textbf{Classical \& explicit families}\\[3pt]
   Products $S^2\!\times\!S^1$, $T^3$, $\Sigma_g\!\times\!S^1$;\\
   zero-Euler Seifert; $\mathrm{Sol}$ (\solref);\\
   $\mathrm{Nil}$ (\cite[Rem.~3.1]{BSV19}; \catalogueref)\extrafamily};

\draw[->, line width=1.25pt, draw=black!85] (4.58, 6.00) -- node[above=2pt, font=\scriptsize\bfseries] {sharp} (5.56, 6.00);

\draw[black!72, dashed, line width=0.95pt, fill=black!18, rounded corners=3.5pt] (11.28, 0.00) rectangle (15.84, 7.90);

\begin{scope}[shift={(13.56, 6.56)}]
  \fill[white, fill opacity=0.88, rounded corners=3pt] (-2.04, -0.94) rectangle (2.04, 0.94);
  \begin{scope}[shift={(0, 0.06)}, xscale=0.94, yscale=0.68]
    \fill[black!10]
      plot[domain=-1:1, samples=41] ({0.80*\x - 0.22}, {0.04*\x + 0.56 + 0.14*(\x*\x - 1)})
      -- plot[domain=-1:1, samples=41] ({0.80 + 0.22*\x}, {0.04 - 0.56*\x + 0.14*(1 - \x*\x)})
      -- plot[domain=1:-1, samples=41] ({0.80*\x + 0.22}, {0.04*\x - 0.56 + 0.14*(\x*\x - 1)})
      -- plot[domain=1:-1, samples=41] ({-0.80 + 0.22*\x}, {-0.04 - 0.56*\x + 0.14*(1 - \x*\x)})
      -- cycle;
    \foreach \vv in {-0.5, 0.0, 0.5} {
      \draw[black!45, line width=0.55pt]
        plot[domain=-1:1, samples=33] ({0.80*\x + 0.22*\vv}, {0.04*\x - 0.56*\vv + 0.14*(\x*\x - \vv*\vv)});
    }
    \foreach \uu in {-0.5, 0.0, 0.5} {
      \draw[black!45, line width=0.55pt]
        plot[domain=-1:1, samples=33] ({0.80*\uu + 0.22*\x}, {0.04*\uu - 0.56*\x + 0.14*(\uu*\uu - \x*\x)});
    }
    \draw[black!88, line width=1.05pt, line join=round]
      plot[domain=-1:1, samples=41] ({0.80*\x - 0.22}, {0.04*\x + 0.56 + 0.14*(\x*\x - 1)})
      -- plot[domain=-1:1, samples=41] ({0.80 + 0.22*\x}, {0.04 - 0.56*\x + 0.14*(1 - \x*\x)})
      -- plot[domain=1:-1, samples=41] ({0.80*\x + 0.22}, {0.04*\x - 0.56 + 0.14*(\x*\x - 1)})
      -- plot[domain=1:-1, samples=41] ({-0.80 + 0.22*\x}, {-0.04 - 0.56*\x + 0.14*(1 - \x*\x)})
      -- cycle;
  \end{scope}
  \node[font=\small\bfseries, text=black!85] at (0, 0.67) {?};
  \node[font=\scriptsize\bfseries, text=black!90] at (0, -0.68) {Hyperbolic $3$-manifolds};
\end{scope}

\node[align=center, text width=4.16cm] at (13.56, 2.86)
  {\textbf{Unsolved closed orientable classes}\\[6pt]
   \begin{tabular}{@{}l@{}}
   $\bullet\;$ Closed hyperbolic\\
   \phantom{$\bullet\;$} $3$-manifolds\\
   $\bullet\;$ Nonzero-Euler Seifert\\
   \phantom{$\bullet\;$} over hyperbolic orbifolds\\
   \phantom{$\bullet\;$} (e.g.\ Brieskorn $\Sigma(2,3,7)$)\\
   $\bullet\;$ Remaining graph manifolds
   \end{tabular}\\[7pt]
   See \textbf{Open Problem~\ref{prob:classification}}\\
   for the classification question.};

\node[draw=black!50, fill=black!3, rounded corners=2.5pt, align=center, inner sep=4.5pt, text width=15.35cm] at (7.92, -1.04)
  {\textbf{Signature reversal vs.\ Riemannian dimension~$3$:} $S^3$ and lens spaces $L(p,q)$ flip from Riemannian flexible \cite{Mat02,Mat03} to Lorentzian rigid (Cor.~\ref{cor:finite-pi1}), while the $\mathrm{Sol}$ and $\mathrm{Nil}$ manifolds above flip from Riemannian rigid to Lorentzian flexible.\\
   \textbf{Higher odd spheres (conjectural):} Rigidity for $S^{2k+1}$ ($k \ge 2$) is posed as an open conjecture in \textbf{Conjecture~\ref{conj:odd-spheres}}.};

\end{tikzpicture}